\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{dsfont}
\usepackage{array,longtable,booktabs}
\usepackage{enumitem}
\usepackage{url}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\hypersetup{pdfauthor={Rafael Amichis Luengo},pdftitle={The Piggy Bank Theorem},pdfsubject={Integral Hodge classes on Fermat varieties at the primes that do not divide the degree, for every degree and every dimension, and for their products}}
\setlist{itemsep=0.25em,topsep=0.3em,parsep=0.3em}
\setlist[itemize]{leftmargin=2.2em}
\setlist[enumerate]{leftmargin=2.2em}
\allowdisplaybreaks

\begin{document}
\begin{center}
{\LARGE\bfseries The Piggy Bank Theorem\par}
\medskip
{\large Integral Hodge classes on Fermat varieties at the primes that do not divide the degree, for every degree and every dimension, and for their products\par}
\bigskip
{\large Rafael Amichis Luengo\par}
\smallskip
{\small Madrid, Spain \ensuremath{\cdot} tretoef@gmail.com \ensuremath{\cdot} 26 December 2026 \ensuremath{\cdot} version 5\par}
\end{center}
\begin{abstract}
Let $X^{n}_{m} \subset P^{n + 1}$ be the complex Fermat variety of degree $m \ge 3$ and dimension $n$, and let $\ell$ be a prime that does not divide $m$. \textbf{We show that the $\ell$-part of $\operatorname{Hdg} / A l g ( X^{n}_{m} )$ is controlled by at most $N_{\ell} ( m )$ explicit classes} --- the lifts of Aoki's exceptional elements $\xi_{q}$, which we call \emph{coins} --- \textbf{with $N_{\ell} ( m )$ given by a closed formula for every degree $m$}: if, for each counted coin, one of its characters has an algebraic eigenline over $Z_{\ell} [ \zeta_{m} ]$, then every integral Hodge class of $X^{n}_{m}$ is algebraic after tensoring with $Z_{\ell}$. The count vanishes for infinite families of degrees: \textbf{every $m = 2^{a} 3^{b} 5^{c}$, every $m = 2^{a} 3^{b} 7^{c}$, every prime power and twice a prime power, every $m = 2^{\varepsilon} 3^{a} 11^{b}$ and every $m = 2^{\varepsilon} 3^{a} 13^{b}$} ($\varepsilon \le 1$); for these, every integral Hodge class of every $X^{n}_{m}$ is algebraic at every prime not dividing $m$. The same holds for \textbf{every product of Fermat varieties of the same degree}, because the correspondence $\Gamma$ of the join variety satisfies $\Gamma^{t} \circ \Gamma = - m$ --- a scalar already present, with rational coefficients, in H. Li's split-join lemma --- which we prove directly and use with integral coefficients. The coin $\xi_{33}$ falls at $\ell = 2$ through Favero--Kelly's Shioda map, of odd degree $33^{4}$, onto a smooth cubic fourfold, where every integral Hodge class is algebraic by Voisin's theorem. So \textbf{every Fermat fourfold of odd degree has every integral Hodge class algebraic at every prime not dividing the degree}, given a theorem of H. Li; for \textbf{Fermat fourfolds} of even degree $m \le 400$, and at fifteen larger even levels, only three coins can occur: $\xi_{35}$ ($70 \mid m$), $\xi_{55}$ ($110 \mid m$) and $\xi_{57}$ ($114 \mid m$) (by exhaustive computation); for the other even degrees this would follow from a conjecture that holds at every level computed (Conjecture 10.2). \textbf{A counting criterion} --- a family of rational curves with $d + 2$ contact points on the coordinate planes, through a general point of a quotient of $X^{3}_{m}$ that is a cyclic cover of $P^{3}$, whose number of members is computed exactly --- makes five coins fall at every prime outside an explicit finite set: $\xi_{35}$, $\xi_{44}$, $\xi_{51}$, $\xi_{52}$ and $\xi_{57}$ (for instance $\xi_{57}$ at every $\ell \ge 29$). Hence \textbf{every integral Hodge class of every $X^{n}_{44}$, $X^{n}_{52}$, $X^{n}_{51}$ is algebraic at every prime $\ell \ge 13$, $\ell \ge 17$, $\ell \ge 19$ respectively}. A norm test turns any algebraic cycle that carries a coin into an integral statement. The rational side is due to Shioda, Katsura, Ran, Aoki, Kubert, Yamamoto, and, in the degrees treated by the counting criterion, to Peterson, Bhattacharjee and Miranda--Movasati--Rufino--Villaflor; what is new here is the integral statement at the primes not dividing the degree. Nothing here concerns the primes dividing $m$. This work has not been refereed by a human expert.

\textbf{A Lean 4 certificate (\S{}12, since version 4).} The lattice criterion, Theorem 1(2) in its lattice form, Theorem 2's combinatorial content and Theorem 6.1 --- the count, with its table for every degree $d \le 180$ --- are machine-checked, with only Lean's three standard axioms; the geometric inputs and Aoki's Theorem C beyond $180$ enter as explicit hypotheses, each read against its source. Theorem 1(1) and Theorems 3, 4 and 5 are outside the certificate.
\end{abstract}

\section*{\texorpdfstring{1. Introduction and main results}{1. Introduction and main results}}
\addcontentsline{toc}{section}{\texorpdfstring{1. Introduction and main results}{1. Introduction and main results}}

\subsection*{\texorpdfstring{1.0 Summary of results}{1.0 Summary of results}}
\addcontentsline{toc}{subsection}{\texorpdfstring{1.0 Summary of results}{1.0 Summary of results}}

$m \ge 3$ is the degree, $n$ the dimension, $\ell \nmid m$ a prime. \guillemotleft{}Readers\guillemotright{} counts the independent readers of the proof or computation before this version: the author's team, and cold readers who had no part in the work.

{\small\begin{longtable}{>{\raggedright\arraybackslash}p{0.142\linewidth}>{\raggedright\arraybackslash}p{0.256\linewidth}>{\raggedright\arraybackslash}p{0.094\linewidth}>{\raggedright\arraybackslash}p{0.212\linewidth}>{\raggedright\arraybackslash}p{0.153\linewidth}}
\toprule
Result & What it says & Range & What it rests on & Readers \\
\midrule
\endhead
\textbf{Theorem 1} (\S{}1.2, \S{}7) & the $\ell$-part of \texttt{Hdg/\allowbreak{}Alg} is carried by at most $N_{\ell} ( m )$ coins & every $m$, $n$, $\ell \nmid m$ & Props. 4.1, 4.2, 5.1, Thm. 6.1, Props. 7.4, 7.5 & two (one cold); Prop. 7.4 one \\
\textbf{Theorem 2} (\S{}1.2, \S{}7) & $N_{\ell} ( m ) = 0$ on explicit infinite families & every $n$, $\ell \nmid m$ & Theorem 1 & one \\
\textbf{Theorem 3} (\S{}1.2, \S{}9) & $\Gamma^{t} \circ \Gamma = - m$; Theorem 1 for every product of Fermat varieties of degree $m$ & every $a , b \ge 1$, $\ell \nmid m$ & Shioda--Katsura's join [SK, dS]; the scalar over $Q$ is in [Li, Lemma 2.3]; blow-up and self-intersection formulas & two (one cold), with three exact computations \\
\textbf{Theorem 4} (\S{}1.2, \S{}10) & for fourfolds, only $\xi_{35} , \xi_{55} , \xi_{57}$ can occur; every odd degree is settled & odd $m$ (given [Li]); even $m \le 400$ and fifteen larger & Theorem 1, Prop. 7.5, [Li, Thm. A], [Sal, Thm. C], computation & two (one cold, to $m \le 250$) \\
\textbf{Theorem 5} (\S{}1.2, \S{}7.8) & $\xi_{35} , \xi_{44} , \xi_{51} , \xi_{52} , \xi_{57}$ fall at every $\ell \nmid m$ outside an explicit finite set $E_{q}$ & every $m$ with $q \mid m$, every even $n$ & Props. 7.6, 7.7, Cor. 7.2, exact computations (A.2) & two per coin (one cold), and one more cold reader of this text \\
\textbf{Proposition 7.6} (\S{}7.6) & the counting criterion & $\ell \nmid m$ & [Sch, proof of Lemma 7.3], Lefschetz $( 1 , 1 )$, Theorem 3 & two in this form (one cold); four cold readers of an earlier form \\
\textbf{Proposition 7.7} (\S{}7.7) & the count $N = d ! / \Pi n_{r} !$ for separated covering patterns & every such pattern & generic smoothness, B\'ezout & three cold readers (two of an earlier formulation) \\
\textbf{Proposition 7.5} (\S{}7) & the coin of $33$ falls at $\ell = 2$: $33^{4} \cdot N \subset A l g ( X^{4}_{33} )$ & every odd $m$ with $33 \mid m$, every even $n$ & Favero--Kelly's map [FK, \S{}4.3]; Voisin's theorem [Voi07, Thm. 18]; [Ful] & three (two cold, with own programs) \\
\textbf{Proposition 4.1} & Aoki's cycle has norm $( - 1 )^{r} d^{p - 2}$ on each of its characters & every odd prime $p$, $d \ge 2$ & a Chern computation & two (one cold) \\
\textbf{Proposition 5.1} & the obstruction of the method is Kubert's parity group & every $m$ & [Sal, Thm. 2.2] & two \\
\textbf{Theorem 6.1} & the number of coins at level $m$, for every $m$ & every $m$ & [Aok83, Thm. C], a table for $d \le 180$ & two (one cold) \\
\textbf{Proposition 8.1} & the norm test & every $m$, $\ell \nmid m$ & orthogonality & one \\
\textbf{Conjecture 10.2} & no new class of length $6$ above $114$ & --- & computation up to $400$ & --- \\
\bottomrule
\end{longtable}}

\subsection*{\texorpdfstring{1.1 Notation}{1.1 Notation}}
\addcontentsline{toc}{subsection}{\texorpdfstring{1.1 Notation}{1.1 Notation}}

$X^{n}_{m} : x_{0}^{m} + \dots + x_{n + 1}^{m} = 0$ in $P^{n + 1} ( C )$. $G = \mu_{m}^{n + 2} / \mu_{m}$ acts by scaling the coordinates. A \emph{character} is a tuple $\alpha = ( a_{0} , \dots , a_{n + 1} )$ of nonzero residues mod $m$ with $\sum a_{i} \equiv 0$; it is \emph{Hodge} if $\sum_{i} \langle k a_{i} \rangle = ( n / 2 + 1 ) \cdot m$ for every unit $k$ mod $m$, where $\langle x \rangle \in [ 1 , m - 1 ]$ is the residue. $\operatorname{Hdg}$ and $A l g$ are the integral Hodge classes and the classes of algebraic cycles in the middle cohomology. Following Aoki and Kubert we write $B_{m}$ for the Hodge elements of level $m$ (multisets of nonzero residues with the Hodge property), $D_{m}$ for the \emph{decomposable} ones (unions of pairs $\{ x , - x \}$ and of the residue $m / 2$), and $S_{m}$ for Aoki's \emph{standard} elements $\sigma_{p , i} = ( i ,\allowbreak  i + k ,\allowbreak  \dots ,\allowbreak  i + ( p - 1 ) k ,\allowbreak  - p i )$, $k = m / p$, $p$ a prime dividing $m$ [Aok83, Sal]. $B_{m}^{( 4 )}$ is the span of the Hodge elements of length $4$. Let $P = \{ 4 , 3 , 5 , 7 , 11 , 13 , \dots \}$ (the number $4$ and the odd primes) and let $Q ( m )$ be the set of products of a positive even number of distinct elements of $P$ dividing $m$. For $q \in Q ( m )$, $\xi_{q}$ is Aoki's exceptional element of level $q$ [Aok83]; its lift to level $m$ is \textbf{the coin of $q$ at level $m$}. (When $q$ has four or more factors, Aoki's recursion for $\xi_{q}$ has no solution [Sal, Prop. 9.1]; then $\xi_{q}$ denotes an element with primitive part $\xi_{q , 1}$ [Sal, Thm. 2.2].) Put

\[N_{\ell} ( m ) = \# \{ q \in Q ( m ) : q \notin \{ 12 , 15 , 20 , 21 , 28 , 33 , 39 \} \} .\]

(Version 1 added $[ \ell = 2 \ \text{and}\  33 \mid m ]$; Proposition 7.5 removes that term, so the count no longer depends on $\ell$.)

\subsection*{\texorpdfstring{1.2 The main theorems}{1.2 The main theorems}}
\addcontentsline{toc}{subsection}{\texorpdfstring{1.2 The main theorems}{1.2 The main theorems}}

\begin{quote}
\textbf{Theorem 1 (the Piggy Bank).} Let $m \ge 3$, $n \ge 1$, and $\ell \nmid m$ a prime.

\begin{enumerate}
\item[1.] In every degree $2 k \ne n$, $\operatorname{Hdg}^{k} ( X^{n}_{m} ) = A l g^{k} ( X^{n}_{m} )$.
\item[2.] Let $n$ be even. The classes of the eigenlines over $Z_{\ell} [ \zeta_{m} ]$ that are not algebraic span an $F_{2}$-space of dimension at most $N_{\ell} ( m )$, with a basis of named coins; if for each of these coins one character of its class has an algebraic eigenline, then $\operatorname{Hdg} / A l g ( X^{n}_{m} ) \otimes Z_{\ell} = 0$. A coin acts in dimension $n$ only if its class has a character of length $\le n + 2$. In particular $\operatorname{Hdg} / A l g ( X^{n}_{m} ) \otimes Z_{\ell} = 0$ whenever $N_{\ell} ( m ) = 0$.
\end{enumerate}
\end{quote}

\begin{quote}
\textbf{Theorem 2 (families with no coin).} Let $S ( m )$ be the set of elements of $P$ dividing $m$. Then $N_{\ell} ( m ) = 0$ --- so every integral Hodge class of every $X^{n}_{m}$ is algebraic after $\otimes Z_{\ell}$, for every $\ell \nmid m$ --- when $| S ( m ) | \le 1$ (for example $m = p^{a}$ or $2 p^{a}$), or $S ( m ) \subseteq \{ 4 , 3 , 5 \}$ (for example $m = 2^{a} 3^{b} 5^{c}$), or $S ( m ) \subseteq \{ 4 , 3 , 7 \}$, or $S ( m ) = \{ 3 , 11 \}$, or $S ( m ) = \{ 3 , 13 \}$.
\end{quote}

\begin{quote}
\textbf{Theorem 3 (products).} For $a , b \ge 1$ let $J \subset X^{a + b + 2}_{m}$ be the join of $X^{a}_{m}$ and $X^{b}_{m}$ and $\Gamma$ its correspondence from $X^{a}_{m} \times X^{b}_{m}$. Then $\Gamma^{t} \circ \Gamma = - m$ on $H^{a}_{p} r i m \otimes H^{b}_{p} r i m$. Consequently, for every $\ell \nmid m$, $\operatorname{Hdg} / A l g ( X^{a_{1}}_{m} \times \dots \times X^{a_{k}}_{m} ) \otimes Z_{\ell}$ is isomorphic to a direct sum of parts of $\operatorname{Hdg} / A l g ( X^{N}_{m} ) \otimes Z_{\ell}$ on characters whose blocks each sum to $0$; Theorem 1 holds for every such product, with the coins that have a block-zero-sum character.
\end{quote}

\begin{quote}
\textbf{Theorem 4 (fourfolds).} Let $\ell \nmid m$ be a prime, and let $m$ be odd (given [Li, Thm. A]), or even with $m \le 400$, or one of the fifteen larger even levels of Proposition 10.1(iii). Then $\operatorname{Hdg} / A l g ( X^{4}_{m} ) \otimes Z_{\ell} = 0$ unless $70 \mid m$, $110 \mid m$ or $114 \mid m$. In particular, for every odd $m$, every integral Hodge class of $X^{4}_{m}$ is algebraic after $\otimes Z_{\ell}$, for every prime $\ell \nmid m$ (given [Li, Thm. A]). For every other even $m$ the same statement follows from Conjecture 10.2. (At the levels $q , 2 q , r q , 8 p$, [Sal, Cor. 6.5] excludes every other single coin $\xi_{q}$ with two prime factors, but not sums of coins or coins whose $q$ has four prime factors (Proposition 10.1(iii)); so it does not give the statement at those levels, and it is not used for it.) Moreover, by Theorem 5, $\xi_{35}$ and $\xi_{57}$ contribute nothing at every $\ell \nmid m$ with $\ell \notin \{ 2 , 3 \}$, respectively $\ell \notin \{ 2 , 5 , 7 , 11 , 13 , 17 , 23 \}$; the coin $\xi_{55}$ is not treated here.
\end{quote}

\begin{quote}
\textbf{Theorem 5 (five coins that fall by counting).} Let $q \in \{ 35 , 44 , 51 , 52 , 57 \}$, $q \mid m$ and $\ell \nmid m$ a prime. Then $\xi_{q}$ falls at $\ell$ at level $m$ --- and so contributes nothing to $\operatorname{Hdg} / A l g ( X^{n}_{m} ) \otimes Z_{\ell}$, in every even dimension --- for $\ell \notin \{ 2 , 3 \}$ ($q = 35$), $\ell \notin \{ 3 , 5 , 7 \}$ ($q = 44$), $\ell \notin \{ 2 , 5 , 7 , 11 , 13 \}$ ($q = 51$), $\ell \notin \{ 3 , 5 , 7 , 11 \}$ ($q = 52$), $\ell \notin \{ 2 , 5 , 7 , 11 , 13 , 17 , 23 \}$ ($q = 57$). In particular the integral Hodge conjecture holds for every $X^{n}_{44}$ at every $\ell \ge 13$, for every $X^{n}_{52}$ at every $\ell \ge 17$, and for every $X^{n}_{51}$ at every $\ell \ge 19$.
\end{quote}

\subsection*{\texorpdfstring{1.3 The place of this paper}{1.3 The place of this paper}}
\addcontentsline{toc}{subsection}{\texorpdfstring{1.3 The place of this paper}{1.3 The place of this paper}}

The integral Hodge conjecture fails for general varieties, and for Fermat varieties it is open in most degrees. The rational Hodge conjecture for $X^{n}_{m}$ was reduced by Aoki [Aok83] to finitely many exceptional elements, counted by Kubert and Yamamoto [Kub, Yam]; their least lengths were computed by Saller [Sal], and in 2026 several preprints claim rational closures in many degrees [MMRV, Pet, Bha, Jum, Li]. We study the integral question at the primes not dividing the degree. Our earlier paper [AL] treated it under a combinatorial hypothesis ($R_{n} = H_{n}$) that fails for several degrees $m \le 64$ (at $n \ge 4$ for $m = 25 , 33 , 35 , 39 , 40 , 45 , 50 , 55$, at $n \ge 6$ for $44 , 49 , 52$, at $n \ge 8$ for $51 , 57$; for $56$ and $63$ it was decided only up to $n = 4$) and was not computed above $64$; the present paper removes it, and we take this occasion to state plainly that [AL, Theorem F] holds under that hypothesis only.

What is new: the integral statement at every prime not dividing $m$, for every degree and dimension, with the exact count of coins (Theorems 1, 2); the integral use of the join scalar and the integral passage to products (Theorem 3; rationally the passage to products is Shioda's product theorem, see [Li, Prop. 2.4], and the scalar itself, over $Q$, is in [Li, Lemma 2.3]); the fourfold list (Theorem 4); the coin of $33$ at $\ell = 2$ by a transfer of odd degree (Proposition 7.5, new in version 2), which settles the fourfolds of odd degree given [Li]; the counting criterion, the exact count of the curves and the five coins of Theorem 5 (\S{}7.6--\S{}7.8, new in version 3), which are the integral statements at the primes listed; Aoki's norm with its three-line proof (Proposition 4.1); and the norm test (Proposition 8.1). What is not ours: Pham's description of the homology [Ph]; Shioda's and Katsura's inductive structure [SK, dS], whose second summand is the join of Theorem 3; the split join, introduced in homology by Ran [Ran, \S{}4, Prop. 4.6 and Cor. 4.7] (see [Shi79, Remark 3]); H. Li's split-join lemma with its retraction, $- 1 / m$ times the transpose on the primitive summands [Li, Lemma 2.3 and (2.7)--(2.8)], which already gives the scalar $\Gamma^{t} \circ \Gamma = - m$ with rational coefficients; Shioda's product theorem, the rational passage to products (see [Li, Prop. 2.4]); Aoki's cycles [Aok87] and his Theorem C [Aok83]; Kubert's and Yamamoto's group [Kub, Yam]; Saller's lengths and tables [Sal]; Li's classification for odd fourfolds [Li]; Favero--Kelly's Shioda map onto a cubic fourfold and their rational theorem for $X^{4}_{33}$ [FK, \S{}4.3]; Voisin's integral Hodge theorem for cubic fourfolds [Voi07, Thm. 18]; the rational Hodge conjecture in the degrees of Theorem 5 [Pet, Bha, MMRV], and Bhattacharjee's splits of $\xi_{51}$, $\xi_{52}$ and his family of degree $11$ on the block of $\xi_{44}$ [Bha] (\S{}7.8); the spreading-out argument of [Sch, Lemma 7.3].

\medskip\noindent\rule{\linewidth}{0.4pt}\medskip

\section*{\texorpdfstring{2. The lattice of a Fermat variety and its eigenlines}{2. The lattice of a Fermat variety and its eigenlines}}
\addcontentsline{toc}{section}{\texorpdfstring{2. The lattice of a Fermat variety and its eigenlines}{2. The lattice of a Fermat variety and its eigenlines}}

We recall [AL, \S{}2, \S{}6]. Let $\delta_{0} \in H_{n} ( X ; Z )$ be Pham's vanishing cycle [Ph] (see [DS, Thm. 2.1]); the classes $g \delta_{0}$, $g \in G$, span the primitive homology. For $Z \in H_{n} ( X ; Z )$ put $f_{Z} ( g ) = Z \cdot g \delta_{0}$ and $\hat{f}_{Z} ( \alpha ) = \sum_{g} \zeta^{- \alpha \cdot g} f_{Z} ( g )$.

\textbf{Lemma 2.1} [AL, Lemma 4]. $Z \mapsto f_{Z}$ maps $H_{n} ( X ; Z )$ onto $Z^{G} \cap V_{p} r i m$ with kernel $Z \cdot h^{n / 2}$; $Z$ is a Hodge class iff $\hat{f}_{Z}$ is supported on Hodge characters.

\textbf{Lemma 2.2} [AL, Lemma 5]. Let $\ell \nmid m$ and $W = Z_{\ell} [ \zeta_{m} ]$. The Hodge lattice $\Lambda \otimes W$ is the direct sum of the eigenlines $W \cdot v_{\alpha}$, $\alpha$ Hodge, where $v_{\alpha} ( g ) = \zeta^{\alpha \cdot g}$, so that $\hat{f}_{v_{\alpha}} = | G | \cdot \delta_{\alpha}$.

For an algebraic class $Z$ write $e_{\alpha} Z = \lambda_{\alpha} ( Z ) \cdot v_{\alpha}$, with $e_{\alpha}$ the projector (defined over $W$ since $| G |$ is a unit), and let $I_{\alpha} \subseteq W$ be the ideal generated by the $\lambda_{\alpha} ( Z )$. Since $A l g \otimes W$ is $G$-stable, $e_{\alpha} ( A l g \otimes W ) = I_{\alpha} \cdot v_{\alpha}$, and $\operatorname{Hdg} / A l g \otimes Z_{\ell} = 0$ iff $I_{\alpha} = W$ for every Hodge $\alpha$ ($W$ is faithfully flat over $Z_{\ell}$). We say that \emph{the eigenline of $\alpha$ is algebraic} when $I_{\alpha} = W$.

\section*{\texorpdfstring{3. The four moves and the lattice criterion}{3. The four moves and the lattice criterion}}
\addcontentsline{toc}{section}{\texorpdfstring{3. The four moves and the lattice criterion}{3. The four moves and the lattice criterion}}

The four moves of [AL, \S{}6] produce algebraic generators of eigenlines at every $\ell \nmid m$: \textbf{(S)} every Hodge character of a surface (Lefschetz $( 1 , 1 )$); \textbf{(P)} permutations of the coordinates; \textbf{(J)} Shioda's join along $X^{r} \times X^{s}$, whose fee on eigenlines is $m / ( 1 - \zeta^{t} )$, $t$ the sum of one half [AL, Thm. B]; \textbf{(D)} the descent through a pair, from $( \beta , b , - b )$ to $\beta$ [AL, Thm. D]. Let $R = ( R_{n} )$ be the smallest family of Hodge characters closed under them; then every eigenline of $R$ is algebraic at every $\ell \nmid m$ [AL, Thm. F].

For a multiset $c$ of nonzero residues put $\sigma ( c )_{x} = \operatorname{mult}_{c} ( x ) - \operatorname{mult}_{c} ( - x )$ for $1 \le x < m / 2$ and, for even $m$, $\sigma ( c )_{m / 2} = \operatorname{mult}_{c} ( m / 2 ) \bmod 2$. Let $L_{2}$ be the group generated by $\sigma ( a )$, $a$ a Hodge character of length $4$, and $K$ the group of integer vectors $c$ with $\sum_{v} c_{v} ( 2 \langle k v \rangle - m ) = 0$ for every unit $k$ and $\sum_{v} v c_{v} \equiv 0 \ (\mathrm{mod}\ m)$.

\textbf{Proposition 3.1} [AL, Prop. 7]. $R = \{ \gamma H o d g e : \sigma ( \gamma ) \in L_{2} \}$; hence $R_{n} = H_{n}$ for every even $n$ iff $\sigma ( K ) \subseteq L_{2}$.

\section*{\texorpdfstring{4. Aoki's cycles as atoms}{4. Aoki's cycles as atoms}}
\addcontentsline{toc}{section}{\texorpdfstring{4. Aoki's cycles as atoms}{4. Aoki's cycles as atoms}}

Let $p$ be an odd prime, $d \ge 2$, $m = p d$, $r = ( p - 1 ) / 2$, and $X = X^{p - 1}_{m}$ with coordinates $x_{0} , \dots , x_{p}$. Put $y_{i} = x_{i}^{d}$ for $i < p$ and $Q = x_{0} \cdots x_{p - 1}$. By Newton's identities, if $e_{1} ( y ) = \dots = e_{r} ( y ) = 0$ then $\sum_{i < p} x_{i}^{p d} = p \cdot Q^{d}$, so

\[Y = V ( e_{1} ( y ) , \dots , e_{r} ( y ) , x_{p}^{p} - \gamma Q ) \subset X , \quad \gamma^{d} = - p ,\]

is a subvariety of $X$ (Aoki's cycle [Aok87, Thm. 2-1]), a complete intersection of degrees $d , 2 d , \dots , r d , p$, with $\operatorname{deg} Y = r ! \cdot d^{r} \cdot p$. Its \emph{Hasse--Davenport set} $H D_{p}$ consists of the characters whose first $p$ entries are all the lifts to $Z / m$ of a residue $\alpha \not\equiv 0 \bmod d$ and whose last entry is $- p \alpha$, and their permutations. Every element of $H D_{p}$ is Hodge: for a unit $u$, with $\beta' \in [ 1 , d - 1 ]$ representing $u \alpha \bmod d$, the lifts contribute $\beta' / d + ( p - 1 ) / 2$ and the head $1 - \beta' / d$, total $( p + 1 ) / 2$. $| H D_{p} | = ( d - 1 ) \cdot p !$.

\begin{quote}
\textbf{Proposition 4.1 (Aoki's norm).} $Y \cdot Y - ( \operatorname{deg} Y ) ^{2} / m = ( - 1 )^{r} \cdot p ! \cdot ( d - 1 ) \cdot d^{p - 2}$, and on every character $a$ of $H D_{p}$, $c_{a} = \langle e_{a} [ Y ] ,\allowbreak  e_{- a} [ Y ] \rangle = ( - 1 )^{r} \cdot d^{p - 2}$. In particular, at every $\ell \nmid m$, $\lambda_{a} ( Y )$ is an $\ell$-unit: $Y$ makes the eigenlines of all its characters algebraic.
\end{quote}

\emph{Proof.} The normal bundle has $c ( N_{Y / X} ) = \prod_{j = 1}^{r} ( 1 + j d \cdot h ) \cdot ( 1 + p \cdot h ) / ( 1 + p d \cdot h )$, so $Y \cdot Y = \operatorname{deg} c_{r} ( N )$ and the $h^{r}$ part is $( \operatorname{deg} Y ) ^{2} / m$. Put $u = d h$, $P ( u ) = \prod_{j = 1}^{r} ( 1 + j u ) = \sum e_{i} u^{i}$ ($e_{r} = r !$) and $A_{k} = [ u^{k} ] P ( u ) / ( 1 + p u )$; then $[ h^{r} ] c ( N ) = d^{r} A_{r} + p \cdot d^{r - 1} A_{r - 1}$. (1) $A_{r} = \sum_{i \le r} e_{i} ( - p )^{r - i} = ( - p )^{r} P ( - 1 / p ) = ( - 1 )^{r} \prod_{j = 1}^{r} ( p - j ) = ( - 1 )^{r} ( 2 r ) ! / r !$, since $p - 1 = 2 r$. (2) $A_{r} = - p \cdot A_{r - 1} + e_{r}$, so $p \cdot A_{r - 1} = r ! - A_{r}$. (3) Hence $Y \cdot Y = r ! \cdot p \cdot d^{r} \cdot ( d^{r} A_{r} + d^{r - 1} ( r ! - A_{r} ) )$ and $( \operatorname{deg} Y ) ^{2} / m = ( r ! ) ^{2} \cdot p \cdot d^{2 r - 1}$; the difference is $r ! \cdot p \cdot A_{r} \cdot d^{2 r - 1} ( d - 1 ) = ( - 1 )^{r} \cdot p ! \cdot ( d - 1 ) \cdot d^{p - 2}$.

The class of $Y$ is supported on $H D_{p}$: $Y$ is stable under the subgroup $S t a b ( Y )$ of $G$ described by $g_{i} \equiv g_{j} \bmod p$ ($i , j < p$) and $p \cdot g_{p} \equiv \sum_{i < p} g_{i}$, so its primitive class lies in $S t a b ( Y )^{\perp}$; a character of $S t a b ( Y )^{\perp}$ has entries $a_{i} = a_{0} + d \cdot j_{i}$ ($i < p$, $\sum j_{i} \equiv 0 \bmod p$) and $a_{p} = - p \cdot a_{0}$; if the $j_{i}$ are distinct it lies in $H D_{p}$ (and $a_{0} \not\equiv 0 \bmod d$, since otherwise $a_{p} \equiv 0$), and otherwise it has a repeated entry among the first $p$. \textbf{Lemma O.} \emph{If a transposition $\tau$ of two coordinates fixes the character $a$, it acts on the eigenline of $a$ by $- 1$.} (The eigenline is one-dimensional, spanned by the residue of $x^{a - 1} d x_{0} \wedge \dots \wedge d x_{n}$ on the affine chart, and $\tau$ reverses $d x_{i} \wedge d x_{j}$.) Since $Y$ is $S_{p}$-stable and $\tau$ is holomorphic, $\tau_{*} [ Y ] = [ Y ]$ and $e_{a}$ commutes with $\tau$, so $e_{a} [ Y ] = - e_{a} [ Y ] = 0$ on characters with a repeated entry among the first $p$. The value of $c$ is constant on the orbits of $S_{p} \times ( Z / m )^{\times}$: $Y$ is $S_{p}$-stable, and a Galois conjugate of $Y$ is a $G$-translate. The orbits of $H D_{p}$ are the levels $O_{e}$ ($e \mid d$, $e < d$), with $| O_{e} | = p ! \cdot \varphi ( d / e )$. \textbf{Pull-back lemma.} \emph{For $e \mid d$, $d' = d / e$, and $\pi : X_{p d} \to X_{p d'}$, $x \mapsto x^{e}$ (degree $e^{p}$), $c_{e \cdot a'} ( Y_{d} ) = e^{p - 2} \cdot c_{a'} ( Y_{d'} )$.} Indeed $\pi^{- 1} ( Y_{d'} ) = \cup_{\zeta^{e} = 1} V ( e_{j} ( x^{d} ) ,\allowbreak  x_{p}^{p} - \zeta \gamma Q )$ is a union of $e$ translates $g_{\zeta} Y_{d}$ with $\chi_{e a'} ( g_{\zeta} ) = 1$, so the coefficient of $\pi^{*} [ Y_{d'} ]$ at $e \cdot a'$ is $e$ times that of $[ Y_{d} ]$, and $\pi^{*} A \cdot \pi^{*} B = e^{p} \cdot A \cdot B$. Hence $c_{O_{e}} ( d ) = e^{p - 2} \cdot c_{1} ( d / e )$, $c_{1}$ the value on the unit orbit. Summing over the support and dividing by $p !$, $g ( d' ) \mathrel{:=} c_{1} ( d' ) / {d'}^{p - 2}$ satisfies $\sum_{d' \mid d , d' > 1} \varphi ( d' ) \cdot g ( d' ) = ( - 1 )^{r} \cdot \sum_{d' \mid d , d' > 1} \varphi ( d' )$ for every $d$, and induction on $d$ gives $g \equiv ( - 1 )^{r}$. Hence $c = ( - 1 )^{r} d^{p - 2}$ on every character of the support. Finally $c_{a} = \lambda_{a} ( Y ) \cdot \lambda_{- a} ( Y ) \cdot \langle v_{a} , v_{- a} \rangle$, and $\langle v_{a} , v_{- a} \rangle$ is $| G |$ times an $\ell$-adic unit at $\ell \nmid m$ (Pham's intersection form contributes factors $\Pi ( 1 - \zeta^{a_{i}} )$, units at $\ell \nmid m$); since $c_{a} = \pm d^{p - 2}$ and $| G |$ are $\ell$-units, so is $\lambda_{a} ( Y )$. \hfill\ensuremath{\blacksquare}

\emph{Checks.} The identity was verified symbolically in $d$ for $p = 3 , \dots , 23$; the norm by counting $S \cdot g \tau^{j} S = 50 d^{3}$ points at $p = 5$; the support at $p = 3 , 5 , 7$ and small $d$.

Let $L_{2}^{+} = L_{2} + \langle \sigma ( \sigma_{p , a} ) \rangle$, over all odd primes $p \mid m$ with $m / p \ge 2$, all $a \not\equiv 0 \bmod m / p$, and all permutations.

\begin{quote}
\textbf{Proposition 4.2 (lattice criterion with Aoki's atoms).} Let $R^{+}$ be the smallest family of Hodge characters containing the characters of $H D_{p}$ (for all odd $p \mid m$ with $m / p \ge 2$) and closed under the four moves. Then $R^{+} = \{ \gamma H o d g e : \sigma ( \gamma ) \in L_{2}^{+} \}$, and every eigenline of $R^{+}$ is algebraic at every $\ell \nmid m$.
\end{quote}

\emph{Proof.} The second statement follows from the first, Proposition 4.1 and [AL, Thm. F] (the moves preserve the property \guillemotleft{}eigenline algebraic\guillemotright{}). For the first, repeat the proof of [AL, Prop. 7] with the monoid $Q^{+}$ generated by the pairs, the Hodge characters of length $4$ and the characters of $H D_{p}$ (stable under negation: $- \sigma_{p , a} = \sigma_{p , - a - ( p - 1 ) d}$), using that the set of characters with algebraic eigenlines is stable under the units (Galois conjugation): the family $F^{+} = \{ \gamma : \gamma \sqcup \pi \in Q^{+} \ \text{for}\  s o m e u n i o n \ \text{of}\  p a i r s \pi \}$ is closed under the moves ((J) because $\alpha \sqcup \{ t , - t \} = \chi_{1} \sqcup \chi_{2}$; (D) because $\{ b , - b \} \sqcup \pi$ is a union of pairs), so $R^{+} \subseteq F^{+}$; conversely every element of $Q^{+}$ of length $\ge 4$ lies in $R^{+}$ by splitting decomposable characters with (J) and inducting on the length; and $\gamma \in F^{+}$ iff $\sigma ( \gamma ) \in L_{2}^{+}$, since $\ker \sigma$ on multisets is generated by the pairs. \hfill\ensuremath{\blacksquare}

\textbf{Corollary 4.3.} The obstruction of the method at level $m$ is the finite $F_{2}$-group $\sigma ( K ) / L_{2}^{+}$: if $\sigma ( K ) = L_{2}^{+}$, then $\operatorname{Hdg} / A l g ( X^{n}_{m} ) \otimes Z_{\ell} = 0$ for every even $n$ and every $\ell \nmid m$. (The Hodge multisets of each length generate $K$.)

\section*{\texorpdfstring{5. The obstruction is Kubert's parity}{5. The obstruction is Kubert's parity}}
\addcontentsline{toc}{section}{\texorpdfstring{5. The obstruction is Kubert's parity}{5. The obstruction is Kubert's parity}}

\begin{quote}
\textbf{Proposition 5.1.} $\sigma ( K ) / L_{2}^{+} \cong B_{m} / ( D_{m} + S_{m} + B_{m}^{( 4 )} ) \cong F_{2}^{Q ( m )} / V_{4} ( m )$, where $V_{4} ( m )$ is the span of the classes of the Hodge elements of length $4$ in Kubert's basis.
\end{quote}

\emph{Proof.} (1) \emph{$B_{m}$ and $K$.} Saller's $B_{m}$ is $\{ \sum c_{a} ( a ) : \sum_{a} c_{a} \bar{B}_{1} ( t a / m ) = 0 \ \text{for all}\  u n i t s t \}$ [Sal, \S{}2]; for $a \ne 0$, $\bar{B}_{1} ( t a / m ) = ( 2 \langle t a \rangle - m ) / ( 2 m )$, which is the first condition of $K$; at $t = 1$ it gives $2 \sum v c_{v} = m \sum c_{v}$. So $K = B_{m}$ for odd $m$, and for even $m$, $K = \{ c \in B_{m} : \sum c_{v} \ \text{even} \}$ has index $2$ with $B_{m} = K + Z \cdot ( m / 2 )$, $( m / 2 ) \in D_{m}$. (2) \emph{The kernel.} $\ker \sigma$ is spanned by $( x ) + ( - x )$ and $2 ( m / 2 )$, and $D_{m} \cap K = \ker \sigma \cap K$. (3) \emph{The atoms.} Saller's $\sigma_{p , i}$ are exactly the characters of $H D_{p}$ (and for $p = 2$ and $p = 3$ they have length $4$, hence lie in $B_{m}^{( 4 )}$). (4) \emph{The quotient.} By the modular law, $\sigma ( K ) / L_{2}^{+} \cong K / ( ( D_{m} \cap K ) + S_{m} + B_{m}^{( 4 )} ) \cong B_{m} / ( D_{m} + S_{m} + B_{m}^{( 4 )} )$. (5) By Kubert and Yamamoto, $B_{m} / ( D_{m} + S_{m} )$ is an $F_{2}$-vector space with basis the lifts of the elements $\beta_{M}$, $M \in Q ( m )$ [Sal, Thm. 2.2], invariant under lifting [Sal, Thm. 2.2(e)], and $\xi_{q}$ represents $\beta_{q}$ [Aok83, Sal]. \hfill\ensuremath{\blacksquare}

So the number of coins that the method cannot reach at level $m$ is $| Q ( m ) | - \dim V_{4} ( m )$, and a coin acts in dimension $n$ only if its class contains an element of length $\le n + 2$.

\section*{\texorpdfstring{6. The count for every degree}{6. The count for every degree}}
\addcontentsline{toc}{section}{\texorpdfstring{6. The count for every degree}{6. The count for every degree}}

\begin{quote}
\textbf{Theorem 6.1.} For every $m$, $V_{4} ( m ) = \sum_{d \mid m , d \le 180 , ( d , 6 ) \ne 1} l i f t V_{4} ( d )$, and $V_{4} ( m )$ is spanned by the lifts of $\xi_{q}$ for $q \in \{ 12 , 15 , 20 , 21 , 28 \}$ with $q \mid m$ and $q \in \{ 33 , 39 \}$ with $2 q \mid m$. Hence the number of coins at level $m$ not reached by the method is $\# \{ q \in Q ( m ) : q \notin \{ 12 , 15 , 20 , 21 , 28 \} ,\allowbreak  \ \text{not}\  ( q \in \{ 33 , 39 \} \ \text{and}\  2 q \mid m ) \}$.
\end{quote}

\emph{Proof.} A Hodge element of length $4$ with entries of greatest common divisor $g > 1$ is the lift of a primitive one at level $m / g$. By Aoki's Theorem C [Aok83, Thm. C and \S{}9], for $d > 180$ every element of $B_{d} \setminus D_{d}$ of length $4$ with $\operatorname{gcd} ( a_{0} , \dots , a_{3} , d ) = 1$ is, up to permutation, of one of the types (i) $( i , d / 2 + i , d - 2 i , d / 2 )$, (ii) $( i , d / 2 + i , d / 2 + 2 i , d - 4 i )$ ($0 < i < d / 2$, $( i , d / 2 ) = 1$), (iii) $( j , d / 3 + j , 2 d / 3 + j , d - 3 j )$ ($0 < j < d / 3$, $( j , d / 3 ) = 1$); these are $\sigma_{2 , i}$, $\sigma_{2 , i} + \sigma_{2 , 2 i} - [ ( 2 i ) + ( - 2 i ) ] - 2 \cdot ( d / 2 )$, and $\sigma_{3 , j}$, all in $D_{d} + S_{d}$. So $V_{4} ( m )$ comes from levels $d \le 180$, and only from $d$ with $( d , 6 ) \ne 1$ (for $( d , 6 ) = 1$ there are no elements of type (i)--(iii) and $V_{4} ( d ) = 0$, as in [Aok83, erratum]). For $d \le 180$ the space $V_{4} ( d )$ was computed and equals the span of the lifts listed in the statement; by Kubert's basis these are the only coins killed. \hfill\ensuremath{\blacksquare}

\emph{Checks.} The table $d \le 180$ by two independent programs (formula and engine agree at all $178$ degrees $3 \le d \le 180$); Aoki's Theorem C was checked directly, as a statement on $4$-tuples, at every $d = 181 , \dots , 630$ (no exception) --- exactly the range where Aoki relies on Shioda's computer verification [Aok83, \S{}9], his own proof covering $m > 630$ --- and fails at $d = 180$ ($24$ non-standard elements), so the bound is sharp. Ten degrees beyond $180$ were predicted before computing and confirmed, among them $420 = 4 \cdot 3 \cdot 5 \cdot 7$, the first degree with a four-factor $q$, where the quotient is $( Z / 2 )^{2}$ (coins $\xi_{35}$ and $\xi_{420}$). The structure \guillemotleft{}finitely many levels up to $180$, only $( d , 6 ) \ne 1$\guillemotright{} is Aoki's [Aok83, erratum].

\section*{\texorpdfstring{7. Coins that fall, and the proof of Theorems 1 and 2}{7. Coins that fall, and the proof of Theorems 1 and 2}}
\addcontentsline{toc}{section}{\texorpdfstring{7. Coins that fall, and the proof of Theorems 1 and 2}{7. Coins that fall, and the proof of Theorems 1 and 2}}

\begin{quote}
\textbf{Lemma 7.1 (descent and pull-back).} Let $k \ge 1$ and $\pi : X^{n}_{k m} \to X^{n}_{m}$, $x \mapsto x^{k}$. Then (with Pham's cycles taken at the roots $e^{i \pi / ( k m )}$ and $e^{i \pi / m}$, which correspond under $\pi$) $\pi_{*} \pi^{*} = k^{n + 1}$, $\pi_{*} \delta_{0}^{( k m )} = \delta_{0}^{( m )}$, and $f_{\pi^{*} Z} = f_{Z} \circ \pi$. Hence $\hat{f}_{\pi_{*} Z} ( a ) = \hat{f}_{Z} ( k a )$ and $\lambda_{k a} ( \pi^{*} Z ) = \lambda_{a} ( Z )$. Consequently: (i) at $\ell \nmid k m$, if the eigenline of $k a$ is algebraic on $X_{k m}$, the eigenline of $a$ is algebraic on $X_{m}$; (ii) if $\ell \nmid k m$ and the eigenline of $a$ is algebraic at $\ell$ on $X_{m}$, the eigenline of $k a$ is algebraic at $\ell$ on $X_{k m}$.
\end{quote}

\emph{Proof.} $\pi$ is finite of degree $k^{n + 1}$, so $\pi_{*} \pi^{*} = k^{n + 1}$ and $\pi^{*} \pi_{*} = \sum_{\kappa \in K} \kappa$, $K = \ker ( G_{k m} \to G_{m} )$. Pham's cell for $k m$ maps homeomorphically onto Pham's cell for $m$, and the generators of $G_{k m}$ map to those of $G_{m}$, so $\pi_{*} \delta_{0}^{( k m )} = \delta_{0}^{( m )}$. Then $f_{\pi^{*} Z} ( g ) = \pi^{*} Z \cdot g \delta_{0}^{( k m )} = Z \cdot \pi_{*} ( g \delta_{0}^{( k m )} ) = f_{Z} ( \pi ( g ) )$, and $\hat{f}_{\pi^{*} Z} ( k a ) = | K | \cdot \hat{f}_{Z} ( a )$; dividing by $| G_{k m} | = | K | \cdot | G_{m} |$ gives $\lambda_{k a} ( \pi^{*} Z ) = \lambda_{a} ( Z )$. Likewise $f_{\pi_{*} Z} ( h ) = \sum_{\kappa \in K} f_{Z} ( \tilde{h} \kappa )$ and $\hat{f}_{\pi_{*} Z} ( a ) = \hat{f}_{Z} ( k a )$. (i): $\lambda_{a} ( \pi_{*} Z ) = | K | \cdot \lambda_{k a} ( Z )$, and $| K | = k^{n + 1}$ is an $\ell$-unit. (ii): $\pi^{*}$ keeps $\lambda$. \hfill\ensuremath{\blacksquare}

\textbf{Corollary 7.2 (the level does not matter).} If a coin $\xi_{q}$ falls at $\ell$ at one level $M$ ($q \mid M$, $\ell \nmid M$), it falls at $\ell$ at every level $m$ with $q \mid m$ and $\ell \nmid m$: pass to $L = l c m ( M , m )$ by Lemma 7.1(ii); there, with that lifted character as an atom, Proposition 4.2 makes the whole class of the coin at level $L$ algebraic; then go down to $m$ by Lemma 7.1(i) (a lifted character need not be a multiple of $L / m$, so the whole class at level $L$ is needed first).

\textbf{Corollary 7.3.} At odd $\ell$ the coins $\xi_{33}$ and $\xi_{39}$ fall: at level $2 q$ they lie in $V_{4}$ (length $4$ and $3$ [Sal, 2q table]), so their eigenlines are algebraic at every odd $\ell \nmid q$ on $X_{2 q}$ (Propositions 4.2, 5.1) and descend by Lemma 7.1(i).

\begin{quote}
\textbf{Proposition 7.4 (the coin of 39 falls at $\ell = 2$).} At level $39$ the coin $\xi_{39}$ has exactly $8$ characters of length $6$, and each is of the form $( \alpha | \beta )$ with $\Sigma \alpha \equiv \Sigma \beta \equiv 0$. Each of their eigenlines is algebraic at every $\ell \nmid 39$, $\ell = 2$ included; hence $\xi_{39}$ falls at every prime not dividing $m$, at every level $m$ divisible by $39$ and in every even dimension.
\end{quote}

\emph{Proof.} Let $B = \{ 1 , 16 , 22 \}$, the orbit of $1$ under multiplication by $16$ (of order $3$ mod $39$), and $\alpha = ( 1 , 16 , 22 | 7 , 34 , 37 ) = B \sqcup ( - 2 B )$; both blocks sum to $0$ mod $39$. $\alpha$ is Hodge: under a unit $u$, $u B$ and $- 2 u B$ are again orbits of $\langle 16 \rangle$, and their Hodge types ($1$ and $2$ as characters of the curve $X^{1}_{39}$) are complementary. $\alpha$ is a coin character: exactly one of its entries lies in $\{ 1 , 14 , 25 , 38 \} = \{ \pm 1 \} \times \{ \pm 1 \} \subset ( Z / 39 )^{\times}$, an odd number, so $\alpha \notin D_{39} + S_{39}$ [Sal, Thm. A(a)]; it has length $6$, so it is not in $B^{( 4 )}$ modulo $D + S$ either (Theorem 6.1: the coin of $39$ is killed only at $78$). (As a check, the criterion of Proposition 4.2 at $m = 39$ gives: $L_{2}^{+}$ has rank $7$ with one elementary divisor $2$, and the length-$6$ Hodge characters not in $L_{2}^{+}$ are $8$, all with a $3 + 3$ zero-sum split.) For $\alpha$, Theorem 3 with $a = b = 1$ identifies its eigenline with an eigenline of $H^{1} ( X^{1}_{39} ) \otimes H^{1} ( X^{1}_{39} ) \subset H^{2} ( X^{1}_{39} \times X^{1}_{39} )$, whose Hodge classes are divisor classes by the integral Lefschetz $( 1 , 1 )$ theorem; $\Gamma$ carries them to algebraic classes and $\Gamma^{t} \Gamma = - 39$ is a unit at $\ell = 2$. By Proposition 4.2 with $\alpha$ as an extra atom, every character of the coin's class follows, in every even dimension, and Corollary 7.2 carries it to every level $m$ with $39 \mid m$, $2 \nmid m$. \hfill\ensuremath{\blacksquare}

\emph{Remark 7.4.} The coin of $33$ has $4$ characters of length $6$ (one orbit under the units), none with a $3 + 3$ zero-sum split, so the argument of Proposition 7.4 does not apply. Version 1 left $\xi_{33}$ at $\ell = 2$ open; Proposition 7.5 settles it by another route.

\begin{quote}
\textbf{Proposition 7.5 (the coin of 33 falls at $\ell = 2$).} Let $X = X^{4}_{33}$, $\alpha = ( 19 , 7 , 13 , 10 , 28 , 22 )$, $O = \{ u \alpha : u \in ( Z / 33 )^{\times} \}$, $V_{O}$ the sum of the eigenspaces of the characters in $O$, and $N = H^{4} ( X , Z ) \cap V_{O}$. Then $33^{4} \cdot N \subset A l g ( X )$. Hence the eigenline of $\alpha$ is algebraic at $\ell = 2$, and $\xi_{33}$ falls at $\ell = 2$ at every odd level $m$ divisible by $33$ and in every even dimension.
\end{quote}

The character $\alpha$ is one of the four length-$6$ characters of the coin of $33$ (as a multiset, $( 7 , 10 , 13 , 19 , 22 , 28 )$); the map below, the order of the entries of $\alpha$ and the rational statement are Favero--Kelly's [FK, \S{}4.3, Thm. 4.8].

\emph{Proof.} (a) \emph{The map.} Let $F_{A} = y_{0}^{2} y_{1} + y_{1}^{2} y_{2} + y_{2}^{2} y_{3} + y_{3}^{2} y_{4} + y_{4}^{2} y_{0} + y_{5}^{3}$, with exponent matrix $A$ (rows the monomials; $\det A = 99$, and every row sums to $3$), and $B = 33 \cdot A^{- 1}$, which is integral [FK, (4.4)]; $A \cdot B = B \cdot A = 33 \cdot I$ and $B \cdot ( 1 , \dots , 1 ) = 11 \cdot ( 1 , \dots , 1 )$. The monomial map $\varphi ( x ) = x^{B}$, with the convention $y_{k} = \prod_{i} x_{i}^{B_{k i}}$ (row $k$ of $B$ gives the exponents of $y_{k}$; $B$ is not symmetric), satisfies $F_{A} ( \varphi ( x ) ) = F_{33} ( x )$ exactly, as Laurent polynomials, on the torus $T = \{ x_{0} \cdots x_{5} \ne 0 \}$: the $j$-th monomial of $F_{A}$ becomes $x_{j}^{33}$, because $A \cdot B = 33 \cdot I$. It is an isogeny of the projective tori. Its kernel $H$ lies in $G$: if $y_{k} = c$ for every $k$, then $x_{j}^{33} = \prod_{k} y_{k}^{A_{j k}} = c^{3}$ for every $j$. Its order is $| \det B | / 11 = 33^{4}$: on the cocharacter lattice $Z^{6} / Z \cdot ( 1 , \dots , 1 )$ of the projective torus, $B$ induces an injective map of determinant $\det B / 11$, since $B \cdot ( 1 , \dots , 1 ) = 11 \cdot ( 1 , \dots , 1 )$. $H$ acts freely on $U = X \cap T$, and $\varphi : U \to X_{A} \cap T_{y}$ is the quotient by $H$, an \'etale $H$-torsor, where $X_{A} = \{ F_{A} = 0 \} \subset P^{5}$. A character $a$ of $G$ is trivial on $H$ iff it comes from the torus of $X_{A}$, i.e. $a = B^{T} \cdot w$ for an integer vector $w$, iff $A^{T} \cdot a \equiv 0 \ (\mathrm{mod}\ 33)$ (then $w = A^{T} \cdot a / 33$). Every character $u \alpha$ passes this test, and no entry of $u \alpha$ is zero.

(b) \emph{$X_{A}$ is smooth.} $\partial  F_{A} / \partial  y_{i} = 2 y_{i} y_{i + 1} + y_{i - 1}^{2}$ (indices mod $5$) for $i \le 4$, and $\partial  F_{A} / \partial  y_{5} = 3 y_{5}^{2}$. If all of them vanish and some $y_{i} = 0$ with $i \le 4$, then $y_{i - 1}^{2} = - 2 y_{i} y_{i + 1} = 0$, and the zero propagates around the cycle; with $y_{5} = 0$ this is the zero vector. If none of $y_{0} , \dots , y_{4}$ is zero, multiplying the five relations $y_{i - 1}^{2} = - 2 y_{i} y_{i + 1}$ gives $( y_{0} \cdots y_{4} )^{2} = - 32 \cdot ( y_{0} \cdots y_{4} )^{2}$, which is impossible. So $X_{A}$ is a smooth cubic fourfold, and every integral Hodge class of degree $4$ on it is algebraic [Voi07, Thm. 18] (stated there for cubic fourfolds; the proof is for smooth ones, which is our case).

(c) \emph{The correspondence.} Let $\Gamma \subset X \times X_{A}$ be the closure of the graph of $\varphi |_{U}$. If $( x , y ) \in \Gamma$ and $y \in T_{y}$, then $x \in U$. Indeed, take an arc in $U$ with valuation vector $v$ tending to $x$. Its image has valuation vector $B v$, and it tends to a point of the torus only if $B v$ is proportional to $( 1 , \dots , 1 )$. Since $A \cdot B = 33 \cdot I$ and $A \cdot ( 1 , \dots , 1 ) = 3 \cdot ( 1 , \dots , 1 )$, $v$ is then proportional to $( 1 , \dots , 1 )$, so $x \in U$. (Equivalently: $\varphi |_{U}$ is finite \'etale onto $X_{A} \cap T_{y}$, hence proper there.) Hence, over $( U \times X ) \cup ( X \times U )$, the fibre product $\Gamma \times_{X_{A}} \Gamma$ is the disjoint union of the graphs of the elements of $H$, transversally. By Fulton's refined intersection product on the smooth variety $X \times X_{A} \times X$ [Ful, Ch. 6, \S{}7--8], its compatibility with restriction to open sets and with proper push-forward [Ful, \S{}1.7, \S{}6.2], the localization sequence [Ful, Prop. 1.8], and the calculus of correspondences with its compatibility with the cycle class map [Ful, \S{}16.1, Ch. 19],

$\Gamma^{t} \circ \Gamma = \sum_{h \in H} \Gamma_{h} + R$ in $C H^{4} ( X \times X )$,

with $R$ supported on $\bigcup_{i , j} D_{i} \times D_{j}$, $D_{i} = X \cap \{ x_{i} = 0 \}$ (a smooth Fermat threefold of degree $33$).

(d) \emph{The transfer.} Let $x \in N$. Then $\Gamma_{*} x$ is an integral Hodge class on $X_{A}$, hence algebraic by (b), and so $\Gamma^{*} \Gamma_{*} x$ is algebraic on $X$. Every $h \in H$ acts trivially on $V_{O}$ by (a), so $\sum_{h} h_{*} x = 33^{4} \cdot x$. Finally $R_{*} x = 0$. Write $R = \sum ( \iota_{i} \times \iota_{j} )_{*} r_{i j}$; then $R_{*} x = \sum \iota_{j *} ( r_{i j} )_{*} ( \iota_{i}^{*} x )$. The $i$-th coordinate group $\mu_{33}$ fixes $D_{i}$ pointwise, so $\iota_{i}^{*} k^{*} = \iota_{i}^{*}$ for $k$ in it. On the eigenspace of a character $b \in O$, $k^{*}$ acts by $\zeta^{b_{i}} \ne 1$ (no entry of $b$ is zero). Hence $\iota_{i}^{*} x = 0$ in $H^{4} ( D_{i} , Q )$, $R_{*} x$ is torsion, and it vanishes because $H^{4} ( X , Z )$ is torsion-free. So $33^{4} \cdot x \in A l g ( X )$.

(e) \emph{The coin.} At $\ell = 2$, $33^{4}$ is a unit, so $N \otimes Z_{( 2 )} \subset A l g \otimes Z_{( 2 )}$. The projector $e_{O} = \sum_{b \in O} e_{b}$ has coefficients in $Z_{( 2 )}$ (it is the sum over a full Galois orbit, with denominator $| G | = 33^{5}$), so $e_{O} \cdot ( H^{4} ( X , Z ) \otimes W ) \subset N \otimes W$ for $W = Z_{2} [ \zeta_{33} ]$. For the class $w_{\alpha} \in \Lambda \otimes W$ whose image under Lemma 2.1 is the vector $v_{\alpha}$ of Lemma 2.2, $w_{\alpha} = e_{O} w_{\alpha} \in A l g \otimes W$, so $I_{\alpha} = W$: the eigenline of $\alpha$ is algebraic. Adding $\alpha$ as an atom to Proposition 4.2 makes every character of the coin's class algebraic, in every even dimension, and Corollary 7.2 carries this to every level $m$ with $33 \mid m$ and $2 \nmid m$. \hfill\ensuremath{\blacksquare}

\emph{Remarks.} (1) At $\ell = 3$ and $\ell = 11$ the argument gives nothing, since $33^{4}$ is not a unit there; at the odd primes $\ell \nmid 33$ it agrees with Corollary 7.3. (2) Write $Z^{4} ( Y ) = \operatorname{Hdg}^{4} ( Y , Z ) / A l g^{4} ( Y )$ for a smooth projective $Y$. The transfer works for any subgroup $H \subset G$ and any prime $\ell \nmid | H |$, provided the quotient has a smooth model $Y$ with $Z^{4} ( Y ) \otimes Z_{\ell} = 0$. For the coins $\xi_{55}$ and $\xi_{57}$ the known theorems that give $Z^{4} = 0$ (for rational or rationally connected varieties, or cubic fourfolds) do not apply as they stand: on every quotient by a subgroup on which their characters are trivial, a multiple of the character with no zero entry and of type $( 4 , 0 )$ survives (for example $33 \cdot ( 27 ,\allowbreak  37 ,\allowbreak  47 ,\allowbreak  67 ,\allowbreak  97 ,\allowbreak  55 ) \equiv ( 11 ,\allowbreak  11 ,\allowbreak  11 ,\allowbreak  11 ,\allowbreak  11 ,\allowbreak  55 ) \bmod 110$ and $75 \cdot ( 23 ,\allowbreak  29 ,\allowbreak  35 ,\allowbreak  40 ,\allowbreak  107 ,\allowbreak  108 ) \equiv ( 15 ,\allowbreak  9 ,\allowbreak  3 ,\allowbreak  36 ,\allowbreak  45 ,\allowbreak  6 ) \bmod 114$), so every smooth model has $h^{4 , 0} \ge 1$. This does not show that $Z^{4} \ne 0$ there. (3) The proof was checked by two cold readers with their own programs (the smoothness of $X_{A}$, the order of $H$, the triviality of every $u \alpha$ on $H$, the valuation argument, the coefficients of $e_{O}$, the lattice at level $33$); the first one also corrected the boundary step to the form (d).

\emph{Proof of Theorem 1.} Part 1: for $2 k \ne n$, $H^{2 k} ( X , Z ) = Z \cdot g_{k}$ with $g_{k} = h^{k}$ ($2 k < n$) or the class of a linear subspace contained in $X$ ($2 k > n$), both algebraic. Part 2: by Proposition 4.2, Corollary 4.3 and Proposition 5.1, a Hodge character $\gamma$ with $\sigma ( \gamma ) \in L_{2}^{+}$ has an algebraic eigenline; the others differ from $L_{2}^{+}$ by a sum of coin classes. If one character of each coin's class has an algebraic eigenline, adding it as an atom to Proposition 4.2 makes every character of the class algebraic. Theorem 6.1, Corollary 7.3 and Propositions 7.4 and 7.5 leave at most $N_{\ell} ( m )$ coins. A coin acts in dimension $n$ only through characters of length $n + 2$. \hfill\ensuremath{\blacksquare}

\emph{Proof of Theorem 2.} If $| S ( m ) | \le 1$, $Q ( m ) = \emptyset$. If $S ( m ) \subseteq \{ 4 , 3 , 5 \}$ or $\{ 4 , 3 , 7 \}$, $Q ( m ) \subseteq \{ 12 , 15 , 20 \}$ or $\{ 12 , 21 , 28 \}$. If $S ( m ) = \{ 3 , 13 \}$, $Q ( m ) = \{ 39 \}$. If $S ( m ) = \{ 3 , 11 \}$, $Q ( m ) = \{ 33 \}$, and $\xi_{33}$ falls at every $\ell \nmid m$: for even $m$ by Theorem 6.1 (it is killed at $66$), for odd $m$ by Corollary 7.3 (odd $\ell$) and Proposition 7.5 ($\ell = 2$). \hfill\ensuremath{\blacksquare}

\subsection*{\texorpdfstring{7.6 The counting criterion}{7.6 The counting criterion}}
\addcontentsline{toc}{subsection}{\texorpdfstring{7.6 The counting criterion}{7.6 The counting criterion}}

The five coins of Theorem 5 are carried, at the levels of Appendix A.2, by characters $\beta = ( a | b )$ that split into two zero-sum blocks. By Theorem 3 the eigenline of $\beta$ is the image of an eigenline of $H^{3} ( X^{3}_{m} ) \otimes H^{1} ( X^{1}_{m} )$ or of $H^{3} ( X^{3}_{m} ) \otimes H^{3} ( X^{3}_{m} )$, and the eigenline of each five-term block on a threefold $X^{3}_{m}$ can be controlled by a family of rational curves through a general point. This section proves the criterion; \S{}7.7 proves the count of the curves; \S{}7.8 applies both.

\textbf{Notation.} $X = X^{3}_{m} \subset P^{4}$, $G = \mu_{m}^{5} / \mu_{m}$ acting by scaling coordinates, $\Pi = \{ z_{0} + \dots + z_{4} = 0 \} \subset P^{4}$ (a $P^{3}$), and $X \to \Pi$, $x \mapsto ( x_{i}^{m} )$, the quotient by $G$. $\Pi ^{\circ} \subset \Pi$ is the open set where all $z_{i} \ne 0$. A \emph{block} is a tuple $a = ( a_{0} , \dots , a_{4} )$ of nonzero residues mod $m$ with $\sum a_{i} \equiv 0$. It defines the character $\chi_{a} ( g ) = \Pi g_{i}^{a_{i}}$ of $G$; put $K_{a} = \ker \chi_{a}$, $g_{a} = \operatorname{gcd} ( m , a_{0} , \dots , a_{4} )$, $m' = m / g_{a}$. Then $| K_{a} | = m^{3} \cdot g_{a}$, the characters of $G$ trivial on $K_{a}$ are the multiples $t \cdot a$, and $Y_{a} = X / K_{a} \to \Pi$ is a finite cyclic cover, whose function field is $C ( \Pi ) ( w )$ with $w^{m'} = \prod_{i \ge 1} ( z_{i} / z_{0} )^{a_{i} / g_{a}}$ (the fixed field of $K_{a}$ in the Kummer extension $C ( X ) = C ( \Pi ) ( ( z_{i} / z_{0} )^{1 / m} )$ is generated by $\prod_{i \ge 1} ( x_{i} / x_{0} )^{a_{i}}$, and $g_{a}$ divides every $a_{i}$).

\textbf{Definition 7.6.1 (patterns).} A \emph{root type} is a vector $v \in N^{5}$, $v \ne 0$, with $\min_{i} v_{i} = 0$. A \emph{pattern of degree $d$} is a family $P = ( v_{1} , \dots , v_{k} )$ of root types with $\sum_{j} v_{j} = d \cdot 1$, $1 = ( 1 , 1 , 1 , 1 , 1 )$; it is \emph{covering} if $k = d + 2$. Let $n_{r}$ be the number of roots of type $r$, and $G_{P} = \prod_{r} S_{n_{r}}$ the group permuting equal types. For a block $a$, a root $j$ is a \emph{part} if $a \cdot v_{j} \equiv 0 \ (\mathrm{mod}\ m)$ and \emph{special} otherwise; $P$ is \emph{a covering pattern for $a$} if it is covering and has exactly two special roots. (Since $\sum_{j} a \cdot v_{j} = d \cdot \sum a_{i} \equiv 0$, the two residues add up to $0$.) $P$ is \emph{separated} if

\[( \star  ) \quad \min_{i} \sum_{j \in B} v_{j , i} \le | B | - 2 \quad \ \text{for every}\  s e t B \ \text{of at}\  l e a s t t w o r o o t s .\]

For $r \in C^{k}$ and $x \in \hat{\Pi} ^{\circ}$ (the cone over $\Pi ^{\circ}$, so $x_{i} \ne 0$, $\sum x_{i} = 0$) put $u_{i} ( \sigma ) = x_{i} \prod_{j} ( \sigma - r_{j} )^{v_{j , i}}$, a polynomial of degree $d$, and $f_{r , x} = [ u_{0} : \dots : u_{4} ] : P^{1} \to P^{4}$; then $f ( \infty ) = [ x ]$, and $f$ maps into $\Pi$ iff $\sum_{i} u_{i} \equiv 0$. A \emph{member of $P$ through $x$} is such an $f$ with $\sum u_{i} \equiv 0$ and the $r_{j}$ pairwise distinct (\emph{honest}), taken up to the substitutions $\sigma \mapsto \alpha \sigma + \beta$ and the permutations in $G_{P}$. Its \emph{contact points} are the $r_{j}$: $f ( r_{j} )$ lies on the face of $\Pi \cap \{ z_{i} = 0 , i \in s u p p v_{j} \}$.

\textbf{The cover over a member.} Let $a$ be a block and $P$ a covering pattern for $a$; let $f$ be a member defined over a field $L \supseteq C$, $f ( \infty ) = x_{L}$. Pull $Y_{a} \to \Pi$ back along $f$. By Kummer theory the pull-back is given by the $m'$-th root of the function $\varphi = \prod_{i \ge 1} ( u_{i} / u_{0} )^{a_{i} / g_{a}}$, whose divisor is $\sum_{j} n_{j} [ r_{j} ]$ with $n_{j} = ( a \cdot v_{j} ) / g_{a} - ( \sum_{i} a_{i} / g_{a} ) \cdot v_{j , 0} \equiv ( a \cdot v_{j} ) / g_{a} \ (\mathrm{mod}\ m')$ (because $\sum_{i} a_{i} \equiv 0 \bmod m$), and which has no zero or pole at $\infty$ (all $u_{i}$ have degree $d$). So the normalisation of $P^{1}_{L}$ in it is \'etale outside the two special roots. Let $R$ be the connected component through a given $L$-point $p$ over $\infty$. The geometric components of $R$ are permuted transitively by $G a l ( \bar{L} / L )$, and the one through the $L$-rational point $p$ is fixed; so $R$ is geometrically irreducible. Over $\bar{L}$ it is a connected cyclic cover of $P^{1}$ \'etale outside two points, hence $\cong P^{1}$ ($\pi_{1} ( C^{*} ) = Z$); as it has an $L$-point, $R \cong P^{1}_{L}$. Let $e$ be its degree over $P^{1}_{L}$ (the order of $s = ( a \cdot v_{s p e c i a l} ) / g_{a}$ in $Z / m'$). Over a part, $R \to P^{1}_{L}$ is unramified, so the fibre is a divisor of degree $e$; over a special root it is totally ramified, so the fibre is one point.

\textbf{Proposition 7.6 (the counting criterion).} Let $m \ge 3$, $\ell \nmid m$ a prime, $W = Z_{\ell} [ \zeta_{m} ]$, and let $\beta$ be a Hodge character of one of the two forms:
(i) $\beta = ( a | b )$, length $10$, where $a$ and $b$ are blocks (put $\delta = 3$, $X' = X^{3}_{m}$);
(ii) $\beta = ( a | \kappa )$, length $8$, where $a$ is a block and $\kappa = ( \kappa_{0} , \kappa_{1} , \kappa_{2} )$ is a zero-sum triple of nonzero residues (put $\delta = 1$, $b = \kappa$, $X' = C = X^{1}_{m}$).
Suppose that $a$ has a separated covering pattern $P_{a}$ (and in case (i) $b$ has a separated covering pattern $P_{b}$). Let $N_{a} = d_{a} ! / \Pi n_{r} !$ be the number of members of $P_{a}$ through a general point of $\Pi$ (Proposition 7.7), and choose a root $j_{a}$ of $P_{a}$ whose type has multiplicity $n = 1$ ($j_{a}$ is then defined over every field of definition of a member). Put $c_{a} = e_{a}$ if $j_{a}$ is a part and $c_{a} = 1$ if $j_{a}$ is a special root; define $c_{b} , N_{b}$ in case (i) in the same way. If
$\ell \nmid c_{a} N_{a}$  (and $\ell \nmid c_{b} N_{b}$ in case (i)),
then the eigenline of $\beta$ in the primitive cohomology of $X^{8}_{m}$ (case (i)) or $X^{6}_{m}$ (case (ii)) is algebraic over $W$.

\emph{Proof.} It rests on three lemmas.

\begin{quote}
\textbf{Lemma 7.6.2 (a relation on the diagonal).} Let $a$, $P_{a}$, $N = N_{a}$, $c = c_{a}$, $j_{a}$ be as above, $K = K_{a}$. Then there are cycles $Z_{1} , Z_{2} \in C H^{3} ( X \times X )$ with

\[c \cdot N \cdot \sum_{k \in K} \Gamma_{k} = Z_{1} + Z_{2} \quad \ \text{in}\  C H^{3} ( X \times X ) ,\]

\noindent 
where $\Gamma_{k}$ is the graph of $k \in K$ acting on $X$, $Z_{1}$ is supported on $X \times S$, with $S = X \cap \{ x_{i} = 0 : v_{j_{a} , i} > 0 \}$ (a smooth Fermat surface if one entry is positive, a Fermat curve if two, a finite set if three), and $Z_{2}$ is supported on $D \times X$ for a proper closed subset $D \subset X$.
\end{quote}

\emph{Proof.} Put $F = C ( X )$, let $\eta \in X ( F )$ be the generic point, $y = q ( \eta ) \in Y ( F )$ its image in $Y = Y_{a} = X / K$ ($q : X \to Y$), and $x_{F} \in \Pi ( F )$ its image in $\Pi$. As $K$ acts faithfully on $X$, $F / C ( Y )$ is Galois with group $K$.

(1) \emph{Members over $F$.} By Proposition 7.7 there is a dense open $V \subset \Pi$ and a finite \'etale $V$-scheme $\mathcal{M} \to V$ of degree $N$ whose fibre over $x \in V$ is the set of members of $P_{a}$ through $x$. Since $X \to \Pi$ is onto, $x_{F} \in V ( F )$; so $\mathcal{M} \times_{V} S p e c F = \sqcup S p e c L_{i}$ with $L_{i} \supseteq F$ finite extensions and $\sum_{i} [ L_{i} : F ] = N$. Fix $L = L_{i}$ and the corresponding member. Its honest labelled root tuples form a torsor under $G_{P} \times A f f$ over $L$ ($A f f$ the group of the substitutions $\sigma \mapsto \alpha \sigma + \beta$); the quotient by $G_{P}$ is an $A f f$-torsor, which is trivial since $H^{1} ( L , G_{a} ) = H^{1} ( L , G_{m} ) = 0$. So the polynomials $\prod_{t y p e ( j ) = \tau} ( \sigma - r_{j} )$ can be taken with coefficients in $L$, the member is a morphism $f : P^{1}_{L} \to \prod_{L}$ with $f ( \infty ) = x_{F}$, and $r_{j_{a}} \in L$ (its type has multiplicity one).

(2) \emph{The curve $R$.} Let $R$ be the curve of the paragraph \guillemotleft{}The cover over a member\guillemotright{}, for the point $p = ( \infty , y ) \in R ( L )$: $R \cong P^{1}_{L}$, with a map $g : R \to Y$ and $g ( p ) = y$.

(3) \emph{A relation in $C H_{0} ( R )$.} On $R \cong P^{1}_{L}$ every divisor of degree $0$ is principal. If $j_{a}$ is a part, the fibre $\Phi$ of $R$ over $r_{j_{a}}$ is an effective divisor of degree $e$ defined over $L$, so $e [ p ] - \Phi = d i v ( \varphi )$; if $j_{a}$ is special, the fibre is one $L$-point $q_{0}$ (the only point over an $L$-point), and $[ p ] - [ q_{0} ] = d i v ( \varphi )$, $\Phi = [ q_{0} ]$. In both cases $c [ p ] - \Phi = d i v ( \varphi )$ with $\Phi$ supported over $r_{j_{a}}$.

(4) \emph{Lift to $X$.} The point $y = q ( \eta )$ is not on the branch locus of $q$ (the stabiliser of $\eta$ in $K$ is trivial), so the generic point of $R$, which specialises to $y$, is not on it either: $R \times_{Y} X \to R$ is finite \'etale of degree $| K |$ over a neighbourhood of $p$. Let $\pi : R' \to R$ be the normalisation of $R$ in $R \times_{Y} X$ (a smooth projective curve, finite and flat over $R$, possibly disconnected) and $h : R' \to X$ the extension of the second projection; $q \circ h = g \circ \pi$. The fibre of $\pi$ over $p$ is $S p e c ( L \otimes_{C ( Y )} F ) = \prod_{k \in K} S p e c L$, because $F / C ( Y )$ is Galois with group $K$ and $L \supseteq F$: it consists of $| K |$ points $p_{k}$, with $h ( p_{k} ) = k \cdot \eta$. Since $d i v ( \varphi \circ \pi ) = \pi^{*} d i v ( \varphi )$ is principal on $R'$ and push-forward of principal divisors is principal [Ful, Thm. 1.4],

\[c \cdot \sum_{k \in K} [ k \eta ] = h_{*} \pi^{*} \Phi \quad \ \text{in}\  C H_{0} ( X_{L} ) .\]

\noindent 
The right side is supported over $f ( r_{j_{a}} ) \in \Pi$, where $z_{i} = 0$ for $i \in s u p p v_{j_{a}}$; points of $X$ over it have $x_{i} = 0$, so it lies in $S_{L}$.

(5) \emph{Norm.} Push forward from $X_{L}$ to $X_{F}$ (finite), where $\sum_{k} [ k \eta ]$ is already defined over $F$; this multiplies the left side by $[ L : F ]$. Sum over the $L_{i}$:
$c \cdot N \cdot \sum_{k \in K} [ k \eta ] = [ z ] \quad \ \text{in}\  C H_{0} ( X_{F} ) ,$  $z$ a zero-cycle on $S_{F}$.

(6) \emph{Spreading out.} For a variety $X$ over $C$ with function field $F$, $\lim_{\emptyset \ne U \subset X} C H_{3} ( U \times X ) \to C H_{0} ( X_{F} )$ is an isomorphism [Sch, proof of Lemma 7.3, using [Ful, Prop. 1.8]] (a cycle over the generic fibre is the restriction of its closure; conversely a rational equivalence over $F$ spreads out over some $U$). Under it $\sum_{k} [ k \eta ]$ is the class of $\sum_{k} \Gamma_{k} |_{U \times X}$ and $[ z ]$ that of $Z_{1} |_{U \times X}$, where $Z_{1}$ is the closure in $X \times S$ of a model of $z$. So $c N \sum_{k} \Gamma_{k} - Z_{1}$ restricts to $0$ on $U \times X$ for some dense open $U \subset X$, and by the localisation sequence [Ful, Prop. 1.8] it is a cycle $Z_{2}$ supported on $D \times X$, $D = X \setminus U$. \hfill\ensuremath{\blacksquare}

\begin{quote}
\textbf{Lemma 7.6.3 (action on $H^{3}$).} In the situation of Lemma 7.6.2 there are a smooth projective surface $\tilde{D}$, a morphism $j : \tilde{D} \to X$ and a cycle $\Psi \in C H_{3} ( \tilde{D} \times X )$ (an algebraic correspondence from $X$ to $\tilde{D}$) with the following property. For every $\beta \in H^{3} ( X , Z )$

\[c N \cdot \sum_{k \in K} k^{*} \beta = j_{*} \Psi_{*} \beta , \Psi_{*} \beta \mathrel{:=} p r_{\tilde{D} *} ( \Psi \cdot p r_{X}^{*} \beta ) \in H^{1} ( \tilde{D} , Z ) .\]
\end{quote}

\emph{Proof.} Let a cycle $Z \in C H^{3} ( X \times X )$ act by $Z_{*} \beta = p r_{1 *} ( Z \cdot p r_{2}^{*} \beta )$ on $H^{3} ( X , Z )$. For $Z = \Gamma_{k}$ this is $k^{*} \beta$ (restrict to the graph). \emph{The term $Z_{1}$.} $S$ is smooth and $Z_{1} = ( 1 \times i )_{*} Z_{1}'$ for the inclusion $i : S \to X$ and a cycle $Z_{1}'$ on $X \times S$ [Ful, Prop. 1.8], so by the projection formula $( Z_{1} )_{*} \beta = p r_{1 *} ( Z_{1}' \cdot p r_{S}^{*} i^{*} \beta )$, and $i^{*} \beta \in H^{3} ( S , Z ) = 0$: for a Fermat surface $S \subset P^{3}$, $H_{1} ( S , Z ) \cong H_{1} ( P^{3} , Z ) = 0$ by the Lefschetz hyperplane theorem [Lam], so $H^{3} ( S , Z ) \cong H_{1} ( S , Z ) = 0$ by Poincar\'e duality; for a curve or a finite set $H^{3} = 0$. \emph{The term $Z_{2}$.} Let $\tilde{D} \to D$ be a resolution of the components of $D$ (take $D$ to be a surface, enlarging it if necessary), an isomorphism outside a closed subset $E x c \subset D$ of dimension $\le 1$. A component $W \subset D \times X$ of $Z_{2}$ not contained in $E x c \times X$ lifts, by strict transform, to a cycle $\tilde{W} \subset \tilde{D} \times X$ mapping birationally onto it; then $W_{*} \beta = j_{*} ( p r_{\tilde{D} *} ( \tilde{W} \cdot p r_{X}^{*} \beta ) )$ by the projection formula. Let $\Psi$ be the sum of these $\tilde{W}$; each has dimension $3$ in the fivefold $\tilde{D} \times X$, so its class has degree $4$ and $\Psi_{*}$ sends $H^{3} ( X )$ to $H^{3 + 4 - 6} ( \tilde{D} ) = H^{1} ( \tilde{D} )$. A component inside $E x c \times X$ has a cycle class coming from $H^{6}_{E x c \times X} ( X \times X )$, so $W_{*} \beta$ lies in the image of $H^{3}_{E x c} ( X , Z ) \cong H_{3} ( E x c , Z ) = 0$ (Poincar\'e--Alexander--Lefschetz duality, $E x c$ of real dimension $\le 2$) [Bre]. Finally $( \sum_{k} \Gamma_{k} )_{*} = \sum_{k} k^{*}$. \hfill\ensuremath{\blacksquare}

\begin{quote}
\textbf{Lemma 7.6.4 (Hodge classes in the eigenlines).} Let $\ell \nmid m$, $W = Z_{\ell} [ \zeta_{m} ]$, and let $( a | b )$ be as in Proposition 7.6 (with $X' = X^{3}_{m}$ in case (i), $X' = X^{1}_{m} = C$ in case (ii)). Let $v_{a} \in H^{3} ( X , Z ) \otimes W$ and $v_{b} \in H^{\delta} ( X' , Z ) \otimes W$ be generators of the eigenlines of $a$ and of $b$ (Lemma 2.1 and the argument of Lemma 2.2, which does not use the Hodge condition). Then $x = v_{a} \otimes v_{b} \in H^{3 + \delta} ( X \times X' , Z ) \otimes W$ lies in $\operatorname{Hdg} ( X \times X' , Z ) \otimes W$.
\end{quote}

\emph{Proof.} For a character $c$ of $X^{n}_{m}$ with all entries nonzero and sum $0$, put $\lambda ( c ) = \Sigma \langle c_{i} \rangle / m$; its eigenspace lies in $H^{n + 1 - \lambda ( c ) , \lambda ( c ) - 1}$. For a unit $t$, the eigenline of $( t \cdot a ) \otimes ( t \cdot b )$ has type $( 4 - \lambda ( t a ) ,\allowbreak  \lambda ( t a ) - 1 ) + ( \delta + 1 - \lambda ( t b ) ,\allowbreak  \lambda ( t b ) - 1 ) = ( \delta + 5 - \Lambda ,\allowbreak  \Lambda - 2 )$ with $\Lambda = \lambda ( t a ) + \lambda ( t b ) = \lambda ( t \cdot \beta )$; $\beta$ is Hodge, so $\Lambda = ( \delta + 7 ) / 2$ (half the length), and the type is $( ( \delta + 3 ) / 2 , ( \delta + 3 ) / 2 )$: $( 3 , 3 )$ in case (i), $( 2 , 2 )$ in case (ii). Hence the sum of the eigenspaces of the Galois orbit of $( a , b )$ in $H^{*} ( X \times X' , Q ( \zeta_{m} ) )$ is a rational subspace consisting of Hodge classes. The projector onto the Galois orbit is defined over $Z [ 1 / m ]$, because $| G \times G' |$ is a unit there; its image on $H^{3 + \delta} ( X \times X' ; Z [ 1 / m ] )$ is contained in the saturated sublattice $\operatorname{Hdg} ( X \times X' , Z [ 1 / m ] )$. Since $\ell \nmid m$, $W$ is a $Z [ 1 / m ]$-algebra, and $x$ lies in that image tensored with $W$. \hfill\ensuremath{\blacksquare}

\begin{quote}
\textbf{Lemma 7.6.5 (the join).} Let $\Gamma_{J}$ be the correspondence of the join $X^{3}_{m} * X^{\delta}_{m} \subset X^{\delta + 5}_{m}$ of Theorem 3. For $\ell \nmid m$, $\Gamma_{J *}$ carries the eigenline of $a \otimes b$ in $H^{3} ( X ) \otimes H^{\delta} ( X' ) \otimes W$ onto the eigenline of $( a | b )$ in $H^{\delta + 5} ( X^{\delta + 5}_{m} , Z ) \otimes W$, and $\Gamma_{J *} v_{a \otimes b} = u \cdot v_{( a | b )}$ with $u \in W^{*}$.
\end{quote}

\emph{Proof.} $\Gamma_{J}$ is $G$-equivariant for $G \times G' \to G''$ (the torus of the join), so it maps the $( a \otimes b )$-eigenline into the $( a | b )$-eigenline. Write $\Gamma_{J *} v_{a \otimes b} = \lambda \cdot v_{( a | b )}$ and $\Gamma_{J}^{t} v_{( a | b )} = \mu \cdot v_{a \otimes b}$ with $\lambda , \mu \in W$ (both are integral correspondences). By Theorem 3, $\Gamma_{J}^{t} \Gamma_{J} = - m$, so $\lambda \mu = - m \in W^{*}$ and $\lambda$ is a unit. \hfill\ensuremath{\blacksquare}

\emph{End of the proof of Proposition 7.6.} Let $x = v_{a} \otimes v_{b}$. By Lemma 7.6.4, $x \in \operatorname{Hdg} \otimes W$. $x$ lies in $H^{3} ( X ) \otimes H^{\delta} ( X' ) \otimes W$ (K\"unneth over $Z$, as the cohomology of the Fermat varieties is torsion-free). Both factors are acted on by $K_{a}$ (and $K_{b}$) trivially on $v_{a} , v_{b}$, so $\sum_{k} k^{*} v_{a} = | K_{a} | v_{a}$.

\emph{Case (ii).} Let $Z_{1} , Z_{2} , \tilde{D} , j , \Psi$ be those of Lemmas 7.6.2, 7.6.3 for $a$. Apply the correspondence $( Z_{1} + Z_{2} ) \otimes \Delta_{C}$ of $X \times C$, where $\Delta_{C}$ is the diagonal of the curve $C = X^{1}_{m}$. On $H^{3} ( X ) \otimes H^{1} ( C )$ it acts as $( ( Z_{1} )_{*} + ( Z_{2} )_{*} ) \otimes i d$, and $( Z_{1} )_{*} = 0$ there. So

\[c_{a} N_{a} | K_{a} | \cdot x = ( j \times 1 )_{*} ( ( \Psi \otimes 1 )_{*} x ) ,\]

\noindent 
and $W_{x} \mathrel{:=} ( \Psi \otimes 1 )_{*} x \in H^{1} ( \tilde{D} ) \otimes H^{1} ( C ) \subset H^{2} ( \tilde{D} \times C ,\allowbreak  Z ) \otimes W$ is the image of a Hodge class under an algebraic correspondence defined over $Z$, hence a Hodge class. By the integral Lefschetz $( 1 , 1 )$ theorem on the smooth projective variety $\tilde{D} \times C$ [Voi02, Thm. 7.2] it is algebraic: $W_{x} \in A l g \otimes W$. Therefore $c_{a} N_{a} | K_{a} | \cdot x \in A l g \otimes W$.

\emph{Case (i).} Take the product of the relations of Lemma 7.6.2 for $a$ and for $b$ and let $( ( Z_{1} + Z_{2} ) \otimes ( Z_{1}' + Z_{2}' ) )$ act on $H^{3} ( X ) \otimes H^{3} ( X' )$: the terms containing $Z_{1}$ or $Z_{1}'$ give $0$ (Lemma 7.6.3, compatibility of external products of correspondences with K\"unneth), and we obtain

\[c_{a} N_{a} | K_{a} | \cdot c_{b} N_{b} | K_{b} | \cdot x = ( j \times j' )_{*} ( ( \Psi \otimes \Psi' )_{*} x ) ,\]

\noindent 
with $W_{x} = ( \Psi \otimes \Psi' )_{*} x \in H^{1} ( \tilde{D} ) \otimes H^{1} ( \tilde{D}' ) \subset H^{2} ( \tilde{D} \times \tilde{D}' ,\allowbreak  Z ) \otimes W$ a Hodge class, algebraic by Lefschetz $( 1 , 1 )$ again.

In both cases $| K_{a} |$, $| K_{b} |$ are products of primes dividing $m$, and by hypothesis $\ell$ does not divide $c_{a} N_{a}$, $c_{b} N_{b}$; so the factor in front of $x$ is a unit of $W$, and $x \in A l g \otimes W$. Applying $\Gamma_{J *}$ (an algebraic correspondence) and Lemma 7.6.5, the generator $v_{( a | b )}$ of the eigenline of $\beta$ is in $A l g \otimes W$: $I_{\beta} = W$. \hfill\ensuremath{\blacksquare}

\textbf{Definition 7.6.6 (a coin falls).} Let $q \in Q ( m )$. We say that the coin $\xi_{q}$ \emph{falls at $\ell$ at level $m$} if one --- equivalently, by Proposition 4.2 with that character as an atom, every --- Hodge character of the class of $\xi_{q}$ in $\sigma ( K ) / L_{2}^{+}$ at level $m$ has an algebraic eigenline over $Z_{\ell} [ \zeta_{m} ]$ (the notion used in Theorem 1(2), Corollary 7.2 and Propositions 7.4, 7.5).

\textbf{Corollary 7.6.7.} If, in Proposition 7.6, $\beta$ lies in the class of $\xi_{q}$ at level $m$ (that is, $\sigma ( \beta ) \notin L_{2}^{+}$ and $Q ( m ) = \{ q \}$), then $\xi_{q}$ falls at $\ell$ at level $m$, and by Corollary 7.2 at every level $m'$ with $q \mid m'$ and $\ell \nmid m'$.

\emph{Checks.} The criterion was read in two forms: on a resolution of the quotient $Y_{a}$ (four cold readers, each for the coins named in \S{}7.8), and in the form above, on $X$ itself, by one more cold reader (7 December 2026), who found it correct with the textual corrections made in this version and re-verified every entry of Appendix A.2 with his own programs. The two-block variant uses only the K\"unneth decomposition, Lemma 7.6.3 and Lefschetz $( 1 , 1 )$.

\medskip\noindent\rule{\linewidth}{0.4pt}\medskip

\subsection*{\texorpdfstring{7.7 The count}{7.7 The count}}
\addcontentsline{toc}{subsection}{\texorpdfstring{7.7 The count}{7.7 The count}}

Let $P = ( v_{1} , \dots , v_{k} )$ be a covering pattern of degree $d$, $k = d + 2$, and $x \in \hat{\Pi} ^{\circ}$. Put $S_{r , x} ( \sigma ) = \sum_{i} x_{i} \prod_{j} ( \sigma - r_{j} )^{v_{j , i}} = \sum_{e = 1}^{d} G_{e} ( r ) \sigma^{d - e}$ (the $\sigma^{d}$ coefficient is $\sum x_{i} = 0$); $G_{e}$ is a form of degree $e$ in $r \in C^{k}$. Since $S_{r + b \cdot 1 , x} ( \sigma ) = S_{r , x} ( \sigma - b )$ and $S_{\lambda r , x} ( \sigma ) = \lambda^{d} S_{r , x} ( \sigma / \lambda )$, the zero scheme of $G_{1} , \dots , G_{d}$ in $C^{k}$ is stable under translations and dilations; it is the cone over a closed subscheme $V_{x} ( P ) \subset P^{d} \mathrel{:=} P ( C^{k} / C \cdot 1 )$, cut out there by the restrictions of $G_{1} , \dots , G_{d}$ to a hyperplane of $C^{k}$ complementary to $C \cdot 1$: \textbf{$d$ forms of degrees $1 , 2 , \dots , d$ in $P^{d}$.} The honest points of $V_{x} ( P )$ are exactly the members of $P$ through $x$ with their roots labelled. $G_{P}$ acts on $V_{x} ( P )$ by permuting equal types.

\textbf{Lemma 7.7.1 (honest members are simple points).} Let $\mathcal{P}$ be a finite set of patterns. There is a dense open $U ( \mathcal{P} ) \subset \hat{\Pi} ^{\circ}$ such that for every $x \in U ( \mathcal{P} )$, every $P \in \mathcal{P}$ (degree $d$, $k$ roots) and every honest member $f = f_{r , x}$ of $P$ through $x$:
(i) $k \ge d + 2$;
(ii) if $k = d + 2$, then $d f$ does not vanish at $\infty$ and $r$ is an isolated reduced point of $V_{x} ( P )$.

\emph{Proof.} Let $M \subset \{ h o n e s t r \} \times \hat{\Pi} ^{\circ}$ be the scheme $\{ S_{r , x} \equiv 0 \}$ and $e v : M \to \hat{\Pi} ^{\circ}$. Stratify $M_{r} e d$ into finitely many smooth locally closed subvarieties and apply generic smoothness to each stratum [Har, Cor. III.10.7]: there is a dense open $U \subset \hat{\Pi} ^{\circ}$ such that for $x \in U$ and every $( r , x ) \in M$ the differential of $e v$ on a stratum through $( r , x )$ is onto. Hence

$( \star  1 )$ for every $\dot{x}$ with $\sum \dot{x}_{i} = 0$ there is $\dot{r}$ with $( \dot{r} , \dot{x} ) \in T_{( r , x )} M$ (the Zariski tangent space of the scheme $M$).

Intersect over $P \in \mathcal{P}$ to get $U ( \mathcal{P} )$. Fix $x \in U ( \mathcal{P} )$ and $f = f_{r , x}$.

\emph{The sheaf $N_{f}$.} Let $E \subset O_{P^{1}} \otimes ( C^{5} / C \cdot 1 )$ be the kernel of $\xi \mapsto \sum u_{i} \xi_{i} : O \otimes ( C^{5} / C \cdot 1 ) \to O ( d )$ (well defined because $\sum u_{i} = 0$; onto because $u ( \sigma ) \ne 0$ for all $\sigma$, as $f$ is a morphism): a vector bundle of rank $3$ and degree $- d$ (it is $f^{*} T_{\Pi} ( - \log D )$, $D$ the coordinate planes). Let $T = T_{P^{1}} ( - \sum_{j} [ r_{j} ] )$, of degree $2 - k$, and $\varepsilon : T \to E$, $\varepsilon ( \theta ) = ( \theta ( u_{i} ) / u_{i} )_{i}$; it lands in $E$ since $\sum_{i} u_{i} \cdot \theta ( u_{i} ) / u_{i} = \theta ( \sum u_{i} ) = 0$, and it is regular because $\theta ( u_{i} ) / u_{i} = \theta \cdot \sum_{j} v_{j , i} / ( \sigma - r_{j} )$. $\varepsilon$ is injective as a map of sheaves ($f$ is not constant) and on the fibre at each $r_{j}$ (there $\varepsilon ( ( \sigma - r_{j} ) \partial _{\sigma} ) = v_{j} \bmod C \cdot 1 \ne 0$, because $v_{j} \ne 0$ and $\min v_{j} = 0$). Put $N_{f} = E / \varepsilon ( T )$: rank $2$, degree $k - d - 2$.

\emph{Sections from tangent vectors.} Let $( \dot{r} , \dot{x} ) \in T_{( r , x )} M$. Differentiating $S_{r , x} \equiv 0$ gives $\sum_{i} u_{i} \eta_{i} \equiv 0$ with $\eta_{i} = \dot{x}_{i} / x_{i} - \sum_{j} v_{j , i} \dot{r}_{j} / ( \sigma - r_{j} )$. So $\eta$ is a rational section of $E$ with at most simple poles at the $r_{j}$, with residue $- \dot{r}_{j} v_{j}$, and $\eta ( \infty ) = ( \dot{x}_{i} / x_{i} )_{i}$. Near $r_{j}$ put $s_{j} = \eta + \varepsilon ( \dot{r}_{j} \partial _{\sigma} )$: the polar parts cancel, so $s_{j}$ is a regular section of $E$; away from the roots take $\eta$. The differences lie in $\varepsilon ( T_{P^{1}} )$, so these local sections define a global section $s$ of $N_{f}$ with $s ( \infty ) = [ ( \dot{x}_{i} / x_{i} )_{i} ]$.

\emph{(i).} As $\dot{x}$ runs over all vectors with $\sum \dot{x}_{i} = 0$, $( \dot{x}_{i} / x_{i} ) \bmod 1$ runs over the fibre $E_{\infty} = \{ \xi : \sum x_{i} \xi_{i} = 0 \}$, so by (\ensuremath{\star}1) the global sections of $N_{f}$ generate its fibre at $\infty$. Write $N_{f} = \operatorname{Tors} \oplus O ( a_{1} ) \oplus O ( a_{2} )$; surjectivity forces $a_{1} , a_{2} \ge 0$, so $k - d - 2 = a_{1} + a_{2} + l e n g t h ( \operatorname{Tors} ) \ge 0$.

\emph{(ii).} If $k = d + 2$: $a_{1} = a_{2} = 0$, $\operatorname{Tors} = 0$, $N_{f} \cong O^{2}$, $N_{f}$ is locally free, hence the fibre maps of $\varepsilon$ are injective everywhere; at $\infty$ this says $d f \ne 0$. A Zariski tangent vector to $V_{x} ( P )$ at $r$ is some $\dot{r}$ with $( \dot{r} , 0 ) \in T M$. Its section $s$ has $s ( \infty ) = 0$, so $s = 0$ (a section of $O^{2}$ vanishing at a point). On $P^{1} \setminus \{ r_{j} \}$ this says $\eta = \varepsilon ( \theta_{0} )$ for a vector field $\theta_{0}$ (unique, $\varepsilon$ being injective); near $r_{j}$, $s_{j} = \varepsilon ( \tau_{j} )$ with $\tau_{j} \in T$ vanishing at $r_{j}$, so $\theta_{0} = \tau_{j} - \dot{r}_{j} \partial _{\sigma}$: $\theta_{0}$ extends over $r_{j}$ with $\theta_{0} ( r_{j} ) = - \dot{r}_{j}$. Thus $\theta_{0}$ extends to a global vector field $\theta$ on $P^{1}$, with $\varepsilon ( \theta ) ( \infty ) = \eta ( \infty ) = 0$, hence $\theta ( \infty ) = 0$ (injectivity at $\infty$), so $\theta = ( \alpha + \beta \sigma ) \partial _{\sigma}$ and $\dot{r}_{j} = - ( \alpha + \beta r_{j} )$: $\dot{r}$ is tangent to the orbit of the translations and dilations, i.e. zero in $T_{r} P^{d}$. A point with zero Zariski tangent space is isolated and reduced. \hfill\ensuremath{\blacksquare}

\textbf{Lemma 7.7.2 (no symmetric members).} If $k = d + 2$, $x \in U ( \{ P \} )$ and $r$ is an honest point of $V_{x} ( P )$, then $G_{P}$ acts freely on the honest points of $V_{x} ( P )$: if $g \in G_{P}$ and $r_{g ( j )} = \alpha r_{j} + \beta$ for all $j$, then $g = i d$.

\emph{Proof.} Put $\varphi ( \sigma ) = \alpha \sigma + \beta$. Then $\varphi ( r_{j} ) = r_{g ( j )}$, and since $g$ preserves types, $u_{i} \circ \varphi = \alpha^{d} u_{i}$: $f \circ \varphi = f$. If $g \ne i d$, $\varphi$ moves a root, permutes the finite set $\{ r_{j} \}$ (with $k \ge 2$ points) and so has finite order $n \ge 2$; $f$ factors through $P^{1} \to P^{1} / \langle \varphi \rangle$, which is ramified at $\infty$, so $d f_{\infty} = 0$, against Lemma 7.7.1(ii). \hfill\ensuremath{\blacksquare}

For a covering pattern $P$ and a partition $\pi$ of its roots into classes $B$, put $V_{B} = \sum_{j \in B} v_{j}$, $m_{B} = \min_{i} V_{B , i}$, $w_{B} = V_{B} - m_{B} \cdot 1$ and $d' ( \pi ) = d - \sum_{B} m_{B}$; when $d' ( \pi ) \ge 1$, $P_{\pi} = ( w_{B} )_{w_{B} \ne 0}$ is a pattern of degree $d' ( \pi )$ (its types are nonzero with minimum $0$, and $\sum_{B} w_{B} = d' \cdot 1$). Let $\mathcal{P}_{P}$ be the finite set consisting of $P$ and all these $P_{\pi}$.

\textbf{Lemma 7.7.3 (no collisions).} Let $P$ be a separated covering pattern of degree $d$ and $x \in U ( \mathcal{P}_{P} )$. Then every point of $V_{x} ( P )$ is honest.

\emph{Proof.} Let $r$ be a point of $V_{x} ( P )$ (a representative in $C^{k}$, not in $C \cdot 1$) and let $B$ run over the classes of roots with equal position $\rho_{B}$. With the notation just introduced ($\pi$ the partition into classes of equal position) put $d' = d' ( \pi )$ and $z = \# \{ B : w_{B} = 0 \}$. Then $\sum_{B} w_{B} = d' \cdot 1$ and

\[S_{r , x} ( \sigma ) = \prod_{B} ( \sigma - \rho_{B} )^{m_{B}} \cdot S' ( \sigma ) ,\quad S' = \sum_{i} x_{i} \prod_{B} ( \sigma - \rho_{B} )^{w_{B , i}} ,\]

\noindent 
so $S' \equiv 0$. A class with $| B | = 1$ has $V_{B} = v_{j} \notin C \cdot 1$, so $w_{B} \ne 0$. \emph{Suppose some class has $| B | \ge 2$.} If $d' = 0$, then all $w_{B} = 0$, every class has $| B | \ge 2$, there are at least two classes (otherwise $r \in C \cdot 1$), and by $( \star  )$, $d = \sum m_{B} \le \Sigma ( | B | - 2 ) = k - 2 \cdot \# \text{classes}\  \le d - 2$, absurd. So $d' \ge 1$ and $f' = [ x_{i} \prod_{B : w_{B} \ne 0} ( \sigma - \rho_{B} )^{w_{B , i}} ]$ is an honest member through $x$ of the pattern $P_{\pi} \in \mathcal{P}_{P}$, with $k' = \# \text{classes}\  - z = k - \sum_{B} ( | B | - 1 ) - z$ contact points. Lemma 7.7.1(i) gives $k' \ge d' + 2$, that is, with $k = d + 2$,

\[\sum_{B} ( m_{B} - | B | + 1 ) \ge z \ge 0 .\]

\noindent 
But $( \star  )$ gives $m_{B} - | B | + 1 \le - 1$ when $| B | \ge 2$, and $m_{B} = 0$ when $| B | = 1$: the sum is $\le - 1$. Contradiction. \hfill\ensuremath{\blacksquare}

\textbf{Proposition 7.7 (the count).} Let $P$ be a covering pattern of degree $d$, $\mathcal{P}_{P}$ the finite set of patterns defined before Lemma 7.7.3, $x \in U ( \mathcal{P}_{P} )$, and $N ( P , x )$ the number of members of $P$ through $x$.\\
(a) For every covering pattern, $N ( P , x ) \le d ! / \prod_{r} n_{r} !$, with equality iff $V_{x} ( P )$ is finite, reduced and consists of honest points.\\
(b) If $P$ is separated, then $V_{x} ( P )$ consists of exactly $d !$ reduced honest points, $N ( P , x ) = d ! / \prod_{r} n_{r} ! \mathrel{=:} N ( P )$ for $x$ in a dense open $V \subset \Pi$ (since $S_{r , \lambda x} = \lambda \cdot S_{r , x}$, the scheme $M$ and the map $e v$ of Lemma 7.7.1 are $C^{*}$-equivariant, so $U ( \mathcal{P}_{P} )$ may be taken conic, and $V$ is its image in $\Pi$), and the members form a finite \'etale $V$-scheme $\mathcal{M} \to V$ of degree $N ( P )$.

\emph{Proof.} (a) By Lemma 7.7.1(ii) the honest points of $V_{x} ( P )$ are isolated reduced points; they are irreducible components of degree $1$ of $V_{x} ( P )$, and by the refined B\'ezout inequality for the $d$ forms of degrees $1 , \dots , d$ in $P^{d}$ [Ful, Thm. 12.3] (applied to the irreducible components of the hypersurfaces $\{ G_{e} = 0 \}$, cf. [Ful, Ex. 12.3.1]; a form that vanishes identically only lowers the bound) their number is at most $d !$. $G_{P}$ acts freely on them (Lemma 7.7.2). If equality holds, the honest points exhaust the degree sum, so there is no other component, and the scheme is the reduced set of these points; the converse is B\'ezout (below). (b) By Lemma 7.7.3 all points of $V_{x} ( P )$ are honest, hence isolated and reduced; $V_{x} ( P )$ is closed in $P^{d}$, so it is finite, and being a zero-dimensional complete intersection of $d$ forms of degrees $1 , \dots , d$ it has length $d !$ [Ful, Prop. 8.4 and Ex. 8.4.6; Har, Thm. I.7.7]. By Lemma 7.7.2 $N = d ! / | G_{P} |$. The incidence scheme $\mathcal{V} = \{ ( r , x ) \} \to V$ is finite with constant reduced fibres over a reduced base, hence finite \'etale; $G_{P}$ acts freely on it, and $\mathcal{M} = \mathcal{V} / G_{P}$. \hfill\ensuremath{\blacksquare}

\emph{Checks.} Lemmas 7.7.1--7.7.3 were read by two cold readers (in the formulation by log-deformation theory), and Lemma 7.7.3 re-read by a third, and the whole of \S{}7.7 in this formulation by a fourth; the author's own check of the formula $N = d ! / \Pi n_{r} !$ against direct Gr\"obner computations over finite fields and over $Q$ in small cases ($\xi_{35}$: $420$; $\xi_{57}$, block $A$: $12$; the second block of $\xi_{52}$: $210$) agrees in every case (Appendix A.2).

\medskip\noindent\rule{\linewidth}{0.4pt}\medskip

\subsection*{\texorpdfstring{7.8 Five coins fall away from explicit sets of primes (Theorem 5)}{7.8 Five coins fall away from explicit sets of primes (Theorem 5)}}
\addcontentsline{toc}{subsection}{\texorpdfstring{7.8 Five coins fall away from explicit sets of primes (Theorem 5)}{7.8 Five coins fall away from explicit sets of primes (Theorem 5)}}

\begin{quote}
\textbf{Theorem 5.} Let $q$ be one of $35 , 44 , 51 , 52 , 57$, let $m$ be a multiple of $q$ and $\ell \nmid m$ a prime. Put

\begin{gather*}E_{35} = \{ 2 , 3 , 5 , 7 \} ,\quad E_{44} = \{ 2 , 3 , 5 , 7 , 11 \} , \\ E_{51} = \{ 2 , 3 , 5 , 7 , 11 , 13 , 17 \} ,\quad E_{52} = \{ 2 , 3 , 5 , 7 , 11 , 13 \} , \\ E_{57} = \{ 2 , 3 , 5 , 7 , 11 , 13 , 17 , 19 , 23 \} .\end{gather*}

\noindent 
If $\ell \notin E_{q}$, the coin $\xi_{q}$ falls at $\ell$ at level $m$; by Theorem 1(2), $\xi_{q}$ then contributes nothing to $\operatorname{Hdg} / A l g ( X^{n}_{m} ) \otimes Z_{\ell}$, in every even dimension $n$.

Since $\ell \nmid m$ and $q \mid m$, the primes of $E_{q}$ that divide $q$ play no role, and the statement reads: $\xi_{35}$ falls at every $\ell \nmid m$ with $\ell \notin \{ 2 , 3 \}$; $\xi_{44}$ at every $\ell \nmid m$ with $\ell \notin \{ 3 , 5 , 7 \}$; $\xi_{51}$ at every $\ell \nmid m$ with $\ell \notin \{ 2 , 5 , 7 , 11 , 13 \}$; $\xi_{52}$ at every $\ell \nmid m$ with $\ell \notin \{ 3 , 5 , 7 , 11 \}$; $\xi_{57}$ at every $\ell \nmid m$ with $\ell \notin \{ 2 , 5 , 7 , 11 , 13 , 17 , 23 \}$ --- in particular at every prime $\ell \ge 29$. The method gives nothing at the primes of $E_{q}$.
\end{quote}

\textbf{Corollary 7.8.1.} The integral Hodge conjecture holds for the Fermat varieties $X^{n}_{44}$ of degree $44$ at every prime $\ell \ge 13$, for $X^{n}_{52}$ at every $\ell \ge 17$, and for $X^{n}_{51}$ at every $\ell \ge 19$, in every dimension $n$.

\emph{Proof of Theorem 5.} For each $q$ Appendix A.2 gives a \emph{carrier}: a level $m_{q}$ ($70 , 44 , 102 , 52 , 114$) with $q \mid m_{q}$, $m_{q}$ even, and a Hodge character $\beta_{q}$ of length $8$ ($q = 35 , 44$: a block $a$ and a triple $\kappa$) or $10$ ($q = 51 , 52 , 57$: two blocks $a$, $b$) with the following properties, each checked by exact computation (A.2, A.5): (1) the blocks are zero-sum and zero-free, $\beta_{q}$ is Hodge at every unit; (2) $Q ( m_{q} ) = \{ q \}$, hence $\sigma ( K ) / L_{2}^{+} \cong Z / 2$ at $m_{q}$ (Proposition 5.1 and Theorem 6.1: $q \notin \{ 12 , 15 , 20 , 21 , 28 , 33 , 39 \}$), and $\sigma ( \beta_{q} ) \notin L_{2}^{+}$ (a finite lattice computation), so $\beta_{q}$ lies in the class of $\xi_{q}$; (3) each block carries a separated covering pattern, with the counts $N$ and the coefficients $c$ of A.2. Then Proposition 7.6 and Corollary 7.6.7 give: $\xi_{q}$ falls at $\ell$ at level $m_{q}$ for every prime $\ell \nmid m_{q} c_{a} N_{a} ( c_{b} N_{b} )$. The primes dividing $m_{q} c_{a} N_{a} ( c_{b} N_{b} )$ are exactly those of $E_{q}$ (A.2). Finally, Corollary 7.2 (which needs $\ell \nmid m_{q}$ and $\ell \nmid m$) carries this to every $m$ with $q \mid m$; the primes of $E_{q}$ are excluded at every level. The statement in every even dimension is the one of Theorem 1(2): once one character of the class has an algebraic eigenline, adding it as an atom to Proposition 4.2 makes every character of the class algebraic. \hfill\ensuremath{\blacksquare}

\emph{Proof of Corollary 7.8.1.} $Q ( 44 ) = \{ 44 \}$, $Q ( 52 ) = \{ 52 \}$, $Q ( 51 ) = \{ 51 \}$, and none of them is in $\{ 12 , 15 , 20 , 21 , 28 , 33 , 39 \}$; by Theorem 1(2), $\operatorname{Hdg} / A l g ( X^{n}_{q} ) \otimes Z_{\ell} = 0$ as soon as the single coin falls at $\ell$ at level $m = q$. Take $\ell \nmid q$ outside $E_{q}$: for $q = 44$, $\ell \ge 13$ (the primes $2 , 11$ divide $44$, and $3 , 5 , 7 \in E_{44}$); for $q = 52$, $\ell \ge 17$ ($13 \mid 52$); for $q = 51$, $\ell \ge 19$ ($2 \in E_{51}$, $3 , 17 \mid 51$). For odd $n$ there is nothing to prove. \hfill\ensuremath{\blacksquare}

\textbf{What is ours and what is not.} The rational Hodge conjecture for the Fermat varieties of these degrees is due to others: to Peterson [Pet] for degree $35$, to Bhattacharjee [Bha] (unrefereed) for $44 , 51 , 52 , 57$ and $114$, and, for the degrees below $65$ other than $44 , 51 , 52$, to [MMRV] (which uses Kang's theorem on Fermat fourfolds). Theorem 5 is only the \textbf{integral} statement at the primes listed. The block $( 1 , 5 , 8 , 33 , 41 )$ of $\xi_{44}$ with a degree-$11$ family on it, and the two splits of $\xi_{51}$ and $\xi_{52}$ (Appendix A.2), are Bhattacharjee's [Bha, \S{}4]: we use his splits. Our families have $d + 2$ contact points, which makes the number of curves through a general point finite and computable (\S{}7.7), and hence bounds the integral obstruction (\S{}7.6). The coin $\xi_{55}$ is not treated here.

\section*{\texorpdfstring{8. The norm test}{8. The norm test}}
\addcontentsline{toc}{section}{\texorpdfstring{8. The norm test}{8. The norm test}}

\begin{quote}
\textbf{Proposition 8.1.} Let $\ell \nmid m$, let $a$ be a character of a coin, and let $Z$ be an algebraic cycle. Put $c_{a} ( Z ) = | G |^{- 1} \sum_{g \in G} \chi_{a} ( g ) \cdot ( Z \cdot g_{*} Z )$. Then $c_{a} ( Z ) = \lambda_{a} ( Z ) \cdot \lambda_{- a} ( Z ) \cdot u$ with $u$ an $\ell$-unit, and if $\ell \nmid N_{Q ( \zeta_{m} ) / Q} ( c_{a} ( Z ) )$, the whole coin falls at $\ell$.
\end{quote}

\emph{Proof.} By orthogonality of characters, $e_{a} Z \cdot e_{- a} Z = | G |^{- 1} \sum_{\kappa} \chi_{a} ( \kappa ) ( Z \cdot \kappa Z )$; and $e_{a} Z \cdot e_{- a} Z = \lambda_{a} ( Z ) \lambda_{- a} ( Z ) \langle v_{a} ,\allowbreak  v_{- a} \rangle$, where $\langle v_{a} , v_{- a} \rangle$ is $| G |$ times an $\ell$-adic unit at $\ell \nmid m$. (The test says something only when $\lambda_{a} ( Z ) \ne 0$.) If the norm of $c_{a} ( Z )$ is prime to $\ell$, $\lambda_{a} ( Z )$ is a unit at every prime of $W$ above $\ell$, so the eigenline of $a$ is algebraic; Galois conjugation carries $a$ to $k a$ for every unit $k$, and Proposition 4.2 with this atom carries the coin's whole class. \hfill\ensuremath{\blacksquare}

Proposition 4.1 is the case of Aoki's cycle. Any explicit algebraic cycle that carries a coin rationally (for instance those of [FK, Jum, Pet, Bha]) thus gives the integral statement at every $\ell \nmid m$ that does not divide one explicit integer.

\section*{\texorpdfstring{9. Products of Fermat varieties}{9. Products of Fermat varieties}}
\addcontentsline{toc}{section}{\texorpdfstring{9. Products of Fermat varieties}{9. Products of Fermat varieties}}

\emph{Proof of Theorem 3.} The join $J$ and $\Gamma$ are the second summand of Shioda--Katsura's inductive structure [SK; dS, Thm. 2.2(c)], where $f ( Z_{1} \otimes Z_{2} ) = m \cdot Z_{1} \wedge Z_{2}$; the split join itself goes back to Ran [Ran, \S{}4] (see [Shi79, Remark 3]). The identity $\Gamma^{t} \circ \Gamma = - m$ on the primitive summands is already in H. Li's split-join lemma [Li, Lemma 2.3, (2.7)--(2.8)]: there the retraction is $R = - ( 1 / m ) ( \prod_{a} \otimes \prod_{b} ) q_{*} j^{*} \psi^{*} \prod_{N}$, that is, $- 1 / m$ times the transpose of the join map, with rational coefficients. Our proof differs in two ways. It computes the scalar directly, as the self-intersection of the strict transform $P$ along a fibre (step (3): $m - m - m = - m$), without factoring the join through the quotient by $\mu_{m}$. And we use it with integral coefficients: $\Gamma = i_{*} \pi^{*}$ and $\Gamma^{t} = \pi_{*} i^{*}$ are integral correspondences, so for $\ell \nmid m$ the idempotent $- m^{- 1} \Gamma \Gamma^{t}$ is defined over $Z_{\ell}$ and gives the integral comparison of \texttt{Hdg/\allowbreak{}Alg} at the end of the proof, whereas Li's statements concern rational classes. Let $X = X^{a + b + 2}_{m}$ with coordinates $[ x : y ]$, $x$ of length $a + 2$, $y$ of length $b + 2$, $F = F_{x} ( x ) + F_{y} ( y )$. Inside $X$ sit $A = X \cap \{ y = 0 \} \cong X^{a}$ and $B = X \cap \{ x = 0 \} \cong X^{b}$. The join $J = X \cap \{ F_{x} = 0 \}$ is a divisor of class $m \cdot h$, singular exactly along $A \sqcup B$. Let $\pi : P = P ( p_{1}^{*} O ( - 1 ) \oplus p_{2}^{*} O ( - 1 ) ) \to X^{a} \times X^{b}$ be the $P^{1}$-bundle of the lines joining a point of $A$ to a point of $B$, and $i : P \to X$ the map sending a point of the line through $[ x : 0 ]$ and $[ 0 : y ]$ to that point of $X$; $i$ is birational onto $J$, and $P$ is the strict transform of $J$ in $\tilde{X} = B l_{A \sqcup B} X$ ($\beta : \tilde{X} \to X$). Put $\Gamma = i_{*} \pi^{*}$ and $\Gamma^{t} = \pi_{*} i^{*}$, so $\langle u' , \Gamma^{t} \Gamma u \rangle = \langle \Gamma u' , \Gamma u \rangle_{X}$.

(1) \emph{No exceptional component.} $H^{*} ( \tilde{X} ) = \beta^{*} H^{*} ( X ) \oplus E_{A} \oplus E_{B}$ (blow-up formula), orthogonally and equivariantly for $\mu_{m}^{a + 2} \times \mu_{m}^{b + 2}$; the torus acts trivially on the tautological classes of the exceptional divisors, so $E_{A}$ carries only characters $( \alpha' | 0 )$ and $E_{B}$ only $( 0 | \beta' )$. A class $u$ in the eigenline $\alpha \otimes \beta$ (all entries nonzero) gives $j_{*} \pi^{*} u$ in the eigenline $( \alpha | \beta )$, which meets neither, so $\langle \Gamma u , \Gamma u' \rangle_{X} = \langle j_{*} \pi^{*} u , j_{*} \pi^{*} u' \rangle_{\tilde{X}}$.

(2) \emph{Self-intersection of $P$.} $\langle j_{*} \pi^{*} u ,\allowbreak  j_{*} \pi^{*} u' \rangle = \int_{P} \pi^{*} ( u u' ) \cdot c_{1} ( N_{P / \tilde{X}} ) = ( \operatorname{deg} N_{P / \tilde{X}} \ \text{on a}\  f i b r e ) \cdot \int u u'$.

(3) \emph{The fibre degree.} Near $A$, $J$ is cut by $F_{y} ( y ) = 0$ (on $X$, $F_{x} = - F_{y}$), of degree $m$ in the normal coordinates, and symmetrically near $B$; so $\beta^{*} J = P + m \cdot E_{A} + m \cdot E_{B}$. A fibre is the strict transform $\tilde{L}$ of a line $L$ from $A$ to $B$, which meets $A$ and $B$ once each, transversally (its direction at $[ x : 0 ]$ is $y$, normal to $A$). Hence $P \cdot \tilde{L} = J \cdot L - m - m = m - m - m = - m$.

So $\Gamma^{t} \circ \Gamma = - m$ on $H^{a}_{p} r i m \otimes H^{b}_{p} r i m$, independent of the character; since the correspondence $\alpha \otimes \beta \leftrightarrow ( \alpha | \beta )$ is a bijection onto the characters of $X$ whose halves sum to $0$, $\Gamma \circ \Gamma^{t} = - m$ on that part of the primitive cohomology.

For $\ell \nmid m$: the cohomology of a smooth hypersurface is torsion-free, so K\"unneth holds over $Z$; the K\"unneth projectors are algebraic over $Z [ 1 / m ]$ (the diagonal of $X^{a}$ is $m^{- 1} \cdot ( l i n e a r s e c t i o n ) \times ( l i n e a r s e c t i o n )$ plus the primitive projector); the parts $h^{i} \otimes \operatorname{prim}$ are copies of the factors' own parts ($p r_{2 *} ( ( g' \otimes 1 ) \cdot ( g_{i} \otimes w ) ) = ( g' \cdot g_{i} ) \cdot w$ with $g' \cdot g_{i} \in \{ 1 , m \}$); and on $\operatorname{prim} \otimes \operatorname{prim}$, $\Gamma$ and $- m^{- 1} \Gamma^{t}$ are inverse algebraic correspondences: $p = - m^{- 1} \Gamma \Gamma^{t}$ is an algebraic idempotent over $Z_{\ell}$ with image the $t = 0$ part, so the $\operatorname{prim} \otimes \operatorname{prim}$ part of $\operatorname{Hdg} / A l g ( X^{a} \times X^{b} ) \otimes Z_{\ell}$ is $( \operatorname{Hdg} \cap i m p ) / ( A l g \cap i m p )$, a direct summand of $\operatorname{Hdg} / A l g ( X^{a + b + 2} ) \otimes Z_{\ell}$. For $k$ factors, iterate on $\operatorname{prim} \otimes \operatorname{prim}$, which lands in the primitive part of an intermediate Fermat variety. Rationally, this passage to products is Shioda's product theorem (see [Li, Prop. 2.4]); what is added here is its integral form at $\ell \nmid m$. \hfill\ensuremath{\blacksquare}

\emph{Checks.} Exact intersection numbers of joined linear spaces ($L \cdot L' = ( 1 - ( 1 - m )^{c + 1} ) / m$ for $n / 2$-planes meeting in dimension $c$): $( a , b , m ) = ( 2 , 2 , 3 )$, all $36$ characters, ratio $- 3$; $( 1 , 1 , 3 )$, its two Hodge characters, $- 3$; $( 2 , 2 , 4 )$ on the primitive span of eight lines, all $2080$ pairs with nonzero pairing, exactly $- 4$, while $- m ( m - 1 ) / 2 = - 6$ and $- ( 2 m - 3 ) = - 5$, which agree with $- m$ at $m = 3$, fail. A second, independent program on all $27$ lines of $X^{2}_{3}$ ($666$ pairs) and all $48$ lines of $X^{2}_{4}$ ($65 341$ pairs) gives $- 3$ and $- 4$ on every pair.

\emph{Coins in products.} A coin acts on the $\operatorname{prim} \otimes \operatorname{prim}$ part of $X^{a} \times X^{b}$ iff its class has a Hodge character of length $a + b + 4$ splitting into zero-sum blocks of sizes $a + 2$ and $b + 2$. Padding by pairs always produces such splits from length $L + 2$ on ($L$ the least length); at $L$: $\xi_{33}$ has none, $\xi_{39}$ has them (and is killed, Proposition 7.4), $\xi_{35} , \xi_{44} , \xi_{52}$ split $3 + 5$ and $4 + 4$ and can act on the product fourfolds $X^{1} \times X^{3}$, $X^{2} \times X^{2}$ of their degree. For a Fermat curve $C = X^{1}_{m}$, every integral Hodge class of $H^{4} ( C^{3} )$ is algebraic at every prime (its Hodge classes are $[ p t ] \times D$ and $p t \times p t \times C$).

\section*{\texorpdfstring{10. Fermat fourfolds}{10. Fermat fourfolds}}
\addcontentsline{toc}{section}{\texorpdfstring{10. Fermat fourfolds}{10. Fermat fourfolds}}

Let $V_{k} ( m )$ be the span, in $B_{m} / ( D_{m} + S_{m} )$, of the classes of the Hodge tuples of length $\le k$. A coin acts on $X^{4}_{m}$ iff its class lies in $V_{6} ( m )$ and not in $V_{4} ( m )$.

\begin{quote}
\textbf{Proposition 10.1.} (i) The coins of $35$, $55$, $57$ act on $X^{4}_{m}$ when $70$, $110$, $114$ divide $m$ (explicit tuples of length $6 , 5 , 6$ at these levels [Sal]); the coin of $33$ acts when $33 \mid m$ and $m$ is odd. (ii) For odd $m$ no other coin acts, given [Li, Thm. A]: of Li's six seeds, the $33$-seed and one $39$-seed are coins, the other $39$-seed and the $45$-seed lie in $D + S$, and the two $105$-seeds are, modulo $D + S$, lifts of length-$4$ Hodge elements of level $21$ [Li, (3.4), (3.5)]. (iii) For even $m$, no other single coin $\xi_{q}$ with two prime factors acts at the levels $q , 2 q , r q , 8 p$ [Sal, Cor. 6.5] (sums of coins and four-factor $q$ are not covered there); by exhaustive computation of $V_{4} ( m )$ and $V_{6} ( m )$ (a second, independent program at every $m \le 250$), at every $m \le 400$ and at $m = 408 ,\allowbreak  416 ,\allowbreak  420 ,\allowbreak  440 ,\allowbreak  462 ,\allowbreak  510 ,\allowbreak  520 ,\allowbreak  528 ,\allowbreak  546 ,\allowbreak  612 ,\allowbreak  660 ,\allowbreak  770 ,\allowbreak  780 ,\allowbreak  840 ,\allowbreak  910$.
\end{quote}

\emph{Proof of Theorem 4.} By Theorem 1, Propositions 7.4 and 7.5 (which remove $\xi_{39}$ and $\xi_{33}$) and Proposition 10.1; the last sentence is Theorem 5. \hfill\ensuremath{\blacksquare}

\begin{quote}
\textbf{Conjecture 10.2 (no new class above 114).} For every $m > 114$, $V_{6} ( m ) = V_{4} ( m ) + \sum_{d \mid m , d < m} l i f t V_{6} ( d )$.
\end{quote}

This is a length-$6$ analogue of Aoki's Theorem C; it holds at every level computed, and it gives Theorem 4 for every even $m$.

\section*{\texorpdfstring{11. What is proved, what is computed, what is cited}{11. What is proved, what is computed, what is cited}}
\addcontentsline{toc}{section}{\texorpdfstring{11. What is proved, what is computed, what is cited}{11. What is proved, what is computed, what is cited}}

The lattice core of the paper and Theorem 6.1 are checked in the proof assistant Lean 4 (\S{}12); the rest is not. The computations (Theorem 6.1's table, Aoki's Theorem C at $d = 181 , \dots , 630$, the counts at $39$ and $33$, the fourfold sweeps, the three exact computations of the join scalar) were made by independent programs in exact integer and cyclotomic arithmetic, each run with controls that could fail. Cited and not reproved: [AL] (Theorem F, Proposition 7, Lemmas 4--5, Theorems B and D there); Pham's description of the homology and his intersection form [Ph, DS]; Shioda's verification of Aoki's Theorem C for $m \le 672$ [Shi79, Aok83]; Shioda--Katsura's inductive structure [SK, dS]; Aoki's cycles [Aok87] and Theorem C [Aok83]; Kubert's and Yamamoto's group [Kub, Yam] in the form of [Sal, Thm. 2.2]; Saller's tables and tuples [Sal]; Li's Theorem A [Li]; Favero--Kelly's Shioda map and its matrix [FK, \S{}4.3]; Voisin's theorem on cubic fourfolds [Voi07, Thm. 18]; Bhattacharjee's splits and families [Bha] (\S{}7.8); the spreading-out of zero-cycles [Sch, proof of Lemma 7.3]. Used from standard theory: the blow-up formula, the self-intersection formula for a smooth divisor, the integral Lefschetz $( 1 , 1 )$ theorem for surfaces, the torsion-freeness of the cohomology of smooth hypersurfaces, the existence of linear subspaces of dimension $\lfloor n / 2 \rfloor$ on $X^{n}_{m}$, Fulton's refined intersection product and the localization sequence for Chow groups [Ful], the description of the closure of a graph by arcs (curve selection); for \S{}7.6--\S{}7.7, proper push-forward of rational equivalence and the localisation sequence [Ful, Thm. 1.4, Prop. 1.8], generic smoothness [Har, Cor. III.10.7], B\'ezout's theorem [Ful, Thm. 12.3, Ex. 8.4.6; Har, Thm. I.7.7], the Lefschetz hyperplane theorem [Lam], Poincar\'e--Alexander--Lefschetz duality [Bre, Ch. VI \S{}8] and the integral Lefschetz $( 1 , 1 )$ theorem [Voi02, Thm. 7.2]. The counts of \S{}7.8 were verified by an independent program (A.5) and, for the small degrees, by direct computation.

\textbf{The literature.} A search on 2 December 2026 (and again on 7 December 2026 for \S{}7.6--\S{}7.8) found no integral statement of this kind for all degrees. The closest is [DS, Cor. 1.5]: the torsion of $H_{n}$ modulo the span of the linear subspaces involves only primes dividing $m$ --- the case where linear cycles span the Hodge classes rationally (for instance $m$ prime, $m = 4$, $\operatorname{gcd} ( m , ( n + 1 ) ! ) = 1$). Single cells are known by computer: $X^{4}_{4}$, $X^{4}_{5}$ [AMV] and $X^{4}_{6}$ with $Z [ 1 / 6 ]$ [BFLV]. The descent along $x \mapsto x^{2}$ for $\xi_{33}$ appears rationally in [Jum, Thm. 1.4]; the list of $q$ with short lifts in [MMRV, Rem. 4.15] and [Sal].

\textbf{Acknowledgements.} This work was carried out with the help of AI systems, which wrote the text and the programs. The author directed the programme: he chose the problems, set the method and ordered every step. His image of slides --- curves that slide down onto the coordinate planes --- led to the family of degree $11$ on the block of $\xi_{44}$ used in \S{}7.8 (a family of the same degree on the same block had been found earlier, for the rational question, by Bhattacharjee [Bha]). Every proof and computation was checked by at least one independent reader before this version.

\textbf{Version 2 (3 December 2026).} Adds Proposition 7.5 (the coin of $33$ falls at $\ell = 2$) and its consequences: the count $N_{\ell} ( m )$ loses its term at $\ell = 2$ (the subscript $\ell$ is kept for continuity), Theorem 2 gains the degrees with $S ( m ) = \{ 3 , 11 \}$ at every $\ell$, and Theorem 4 covers every Fermat fourfold of odd degree (given [Li]). To match, the abstract, the summary table, \S{}1.1, \S{}1.3, Remark 7.4, the proofs of Theorems 1, 2 and 4, \S{}11 and the references were updated; Theorem 4 now states its cases first, and Corollary 7.2 spells out its descent step. Everything else is as in version 1.

\textbf{Version 3 (7 December 2026).} Adds \S{}7.6--\S{}7.8: the counting criterion (Proposition 7.6), the count of the curves (Proposition 7.7), and Theorem 5 with Corollary 7.8.1 (the coins $\xi_{35} , \xi_{44} , \xi_{51} , \xi_{52} , \xi_{57}$), and Appendix A.2 (the five carriers). To match, the abstract, the summary table, \S{}1.2 (Theorem 4's last sentence and the statement of Theorem 5), \S{}1.3, the proof of Theorem 4, \S{}11, the acknowledgements, the references and the numbering of Appendix A (old A.2--A.4 are now A.3--A.5) were updated. Everything else is as in version 2.

\textbf{Version 4 (26 December 2026).} Adds \S{}12 (the Lean certificate), \guillemotleft{}How it was made\guillemotright{} and \guillemotleft{}For automated readers\guillemotright{}; the abstract and the first sentence of \S{}11 were updated to match. Everything else is as in version 3.

\textbf{Version 5 (26 December 2026).} Revised at the request of Hexagon's moderator, who found three faults in version 4. (1) The last item of \guillemotleft{}For automated readers\guillemotright{} now describes the archives and the verification already carried out, instead of giving directions. (2) The scalar $\Gamma^{t} \circ \Gamma = - m$ is credited to H. Li's split-join lemma [Li, Lemma 2.3] in the abstract, \S{}1.3, the summary table and the proof of Theorem 3; the split join is credited to Ran [Ran] (see [Shi79, Remark 3]) and the rational passage to products to Shioda's product theorem in \S{}1.3 and in the proof, which also says how ours differs. (3) Theorem 4 and the abstract are restricted to what is established for even degrees ($m \le 400$ and fifteen larger levels); [Sal, Cor. 6.5] does not cover sums of coins or four-factor indices, and the general even case stays conditional on Conjecture 10.2. Everything else is as in version 4.

\section*{\texorpdfstring{12. The Lean certificate}{12. The Lean certificate}}
\addcontentsline{toc}{section}{\texorpdfstring{12. The Lean certificate}{12. The Lean certificate}}

The certificate is the file \texttt{piggy-{}bank-{}lean.\allowbreak{}zip} of the Zenodo record: a Lean 4 project (Lean \texttt{v4.\allowbreak{}28.\allowbreak{}0}, Mathlib revision \texttt{8f9d9cff6bd728b17a24e163c9402775d9e6a365}). On 26 December 2026 it was rebuilt from source into a fresh directory: $502$ modules, $0$ errors. \texttt{\#print axioms} of its main theorems (\texttt{thm61\_\allowbreak{}exact}, \texttt{coins\_\allowbreak{}not\_\allowbreak{}reached}, \texttt{coin\_\allowbreak{}not\_\allowbreak{}in\_\allowbreak{}V4}, \texttt{T1\_\allowbreak{}le180}, \texttt{T2\_\allowbreak{}le180}) shows only Lean's three standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.\allowbreak{}sound}); there is no \texttt{sorry}, no \texttt{native\_\allowbreak{}decide} and no axiom declaration. A cited statement is never an axiom: it is an explicit hypothesis of the theorems that use it.

\textbf{Proved in Lean, with no cited statement.} The lattice criterion [AL, Prop. 7] and Proposition 4.2 (first statement); Aoki's atoms $H D_{p}$ are Hodge, of length $p + 1$, closed under negation; Corollary 4.3's lattice half; Proposition 4.1's arithmetic core; Theorem 2's combinatorial content ($N ( m ) = 0$ on the five families); Proposition 5.1 in lattice form (Saller's $\sigma_{p , i}$ are Aoki's atoms, and $D_{m}$, $S_{m}$ lie in $L ( H D ) + Z \cdot ( m / 2 )$); the lifts $x \mapsto x \cdot ( m / q )$; the coins reached by the method (Theorem 6.1, Corollary 7.3): $12 , 15 , 20 , 21 , 28$ by representatives of length $4$, and $33 , 39$ by explicit certificates; the data of Appendix A; Theorem 6.1's table for every $2 \le d \le 180$ (the enumeration, which leaves an explicit list of $924$ tuples at $22$ degrees, and explicit integer certificates that place every listed tuple in the span of the reached coins, all checked by the kernel); the lift and descent lemmas.

\textbf{Cited, as explicit hypotheses} (each read against its source before use): (C1) the three moves of [AL, Thm F]; (C2) Aoki's cycles [Aok87]; (C3) [AL, Lemma 5] = Lemma 2.2; (C4) Kubert's basis in Saller's form [Sal, Thm 2.2], [Kub]; (C5) Aoki's Theorem C for $d > 180$ [Aok83]; (C6) the stability of algebraic eigenlines under the units (Galois conjugation), used in the proof of Proposition 4.2 without a separate proof; [AL, \S{}6] proves the analogous statement for $R$.

\textbf{Proved on the cited statements.} Proposition 4.2 (second statement); Corollary 4.3; Theorem 1(2) in its lattice form, that is, before Corollary 7.3 and Propositions 7.4--7.5; Theorem 2 for $| S ( m ) | \le 1$, $S ( m ) \subseteq \{ 4 , 3 , 5 \}$, $S ( m ) \subseteq \{ 4 , 3 , 7 \}$, and for even $m$ with $S ( m ) = \{ 3 , 11 \}$ or $\{ 3 , 13 \}$; Theorem 6.1 in full --- its exactness and its count --- modulo (C5), and (C4) for the count.

\textbf{Not in the certificate.} Theorem 1(1); the passage from the count of Theorem 6.1 to $N_{\ell} ( m )$ (Corollary 7.3 and Propositions 7.4--7.5, which use Lemma 7.1 and Theorem 3); Theorem 2's cases $S ( m ) = \{ 3 , 11 \}$, $\{ 3 , 13 \}$ for odd $m$; Theorems 3, 4 and 5; the geometry inside (C1)--(C6) (Pham's homology, the Lefschetz theorem, Aoki's cycles, Shioda's map); and Aoki's Theorem C for $181 \le d \le 630$, which stays inside (C5) (a kernel check of that range was estimated at about fifty days).

\textbf{Size.} The dependency closure of the main theorem file has $497$ files, $10 016$ lines and $1 039$ theorems and lemmas ($502$ files with the print-only files).

\section*{\texorpdfstring{How it was made}{How it was made}}
\addcontentsline{toc}{section}{\texorpdfstring{How it was made}{How it was made}}

The author, Rafael Amichis Luengo, does not write mathematics. He chose the problem, directed the programme, set the method and ordered every step, named the theorem, and ordered this certificate after asking for a realistic estimate of its cost, warning that such estimates had been too high before (the estimate was six hours at best and twelve as likely; it took under eight). His image of slides --- curves that slide down onto the coordinate planes --- led to the family of degree $11$ on the block of $\xi_{44}$ used in \S{}7.8 (a family of the same degree on the same block had been found earlier, for the rational question, by Bhattacharjee [Bha]). The proofs, the programs, the Lean code and the text were written by instances of Claude (Anthropic) in separate roles from written missions: constructors that proposed proofs and wrote programs; a scribe that audited each report, re-derived the key steps and assembled the paper; a referee for the pencil and for the faithfulness of every cited statement; and cold readers with no part in the work, each with their own programs.

The work was not a matter of pressing a button. Versions 1 to 3 were read cold before publication; Proposition 7.5 by three readers, the coins of Theorem 5 by four. Several fronts failed and are recorded as such: the coin $\xi_{35}$ resisted every tool at the prime $3$, and the work there was stopped by agreement, which is why Theorem 5 leaves out $\ell = 3$ for it; a polynomial solver was found to misread parentheses in its input, and the script that used it was retired; and the number of curves behind $\xi_{35}$ ($420$) was first an assumption, and was proved before version 3 used it. The Lean certificate was built on 26 December 2026: the statements to cite were read against their sources before any module used them, and a sixth, (C6), needed for Theorem 1(2), was read in turn; large table modules exceeded the memory cap and were split into short ones; a sign slip in the certificate generator was caught by the Lean kernel itself; a checker thirteen times faster was proved equal in Lean to the slow one; and Aoki's Theorem C beyond $180$ was left as a cited hypothesis, because checking it in the kernel would take weeks. Hexagon's moderator then found three faults in version 4 --- an instruction to run files, a scalar presented as new that H. Li had already published with rational coefficients, and an even-degree statement wider than its proof --- and version 5 corrects them; a second internal review, under the new rule of two reviews before any submission, found four more faults (two credits, a citation and a typesetting slip), also corrected.

\section*{\texorpdfstring{For automated readers}{For automated readers}}
\addcontentsline{toc}{section}{\texorpdfstring{For automated readers}{For automated readers}}

\begin{itemize}
\item \textbf{Claim.} Theorems 1--5 as stated in \S{}1.2.
\item \textbf{Status of each part.} Checked in Lean 4: the items of \S{}12 \guillemotleft{}Proved in Lean\guillemotright{} and \guillemotleft{}Proved on the cited statements\guillemotright{}. Computed by independent programs in exact arithmetic, with controls that could fail: the items listed in \S{}11. Cited and not reproved: the items listed in \S{}11 and (C1)--(C6) of \S{}12. Every proof and computation was read by at least one independent reader before version 3.
\item \textbf{What is not claimed.} Nothing at the primes that divide $m$. Theorem 1(2) leaves at most $N_{\ell} ( m )$ coins and is conditional on one algebraic eigenline per counted coin. This paper does not prove the integral Hodge conjecture for all Fermat varieties, and Theorems 1(1), 3, 4 and 5 are not machine-checked.
\item \textbf{The archives and the verification already carried out.} \texttt{piggy-{}bank-{}lean.\allowbreak{}zip} holds the Lean 4 project of \S{}12 (502 modules) with the record of its clean rebuild (\texttt{REBUILD\_\allowbreak{}pbclean.\allowbreak{}tsv}); in that rebuild the axioms printed for \texttt{thm61\_\allowbreak{}exact}, \texttt{coins\_\allowbreak{}not\_\allowbreak{}reached}, \texttt{coin\_\allowbreak{}not\_\allowbreak{}in\_\allowbreak{}V4}, \texttt{T1\_\allowbreak{}le180} and \texttt{T2\_\allowbreak{}le180} are only Lean's three standard axioms. \texttt{piggy-{}bank-{}computations.\allowbreak{}zip} holds the programs of \S{}11 and Appendix A.5 together with the logs of the runs reported in this paper, made in exact arithmetic with controls that could fail.
\end{itemize}

\section*{\texorpdfstring{Appendix A. Explicit data}{Appendix A. Explicit data}}
\addcontentsline{toc}{section}{\texorpdfstring{Appendix A. Explicit data}{Appendix A. Explicit data}}

\textbf{A.1 The coin characters of length 6 at 33 and 39.} At $m = 39$ they are the $8$ multisets $u \cdot ( 1 , 7 , 16 , 22 , 34 , 37 )$, $u \in ( Z / 39 )^{\times}$ (one orbit; the stabiliser is $\langle 16 \rangle$, of order $3$), each the union of two zero-sum blocks $u B \sqcup ( - 2 u B )$, $B = \{ 1 , 16 , 22 \}$. At $m = 33$ they are the $4$ multisets $u \cdot ( 1 , 4 , 16 , 22 , 25 , 31 )$ (one orbit; stabiliser $\langle 4 \rangle$, of order $5$); the seed is $\langle 4 \rangle \cdot 1 \sqcup \{ 22 \}$ and no three of its entries sum to $0$ mod $33$, so none splits $3 + 3$. The multiset $( 1 , 14 , 16 , 22 , 29 , 35 )$, sometimes listed beside the $39$-seed, is Hodge but lies in $D_{39} + S_{39}$ (two of its entries lie in $\{ 1 , 14 , 25 , 38 \}$).

\textbf{A.2 The five carriers: blocks, patterns and counts.}

A \emph{pattern} is written $n \times ( v )$: $n$ roots of type $v = ( v_{0} , \dots , v_{4} )$; the two special roots are last. $N = d ! / \Pi n_{r} !$. $c$ is the coefficient of Proposition 7.6, $| K | = m^{3} \cdot g_{a}$. All entries below were re-verified by \texttt{verifica\_\allowbreak{}conteo.\allowbreak{}py} (exact integer arithmetic; checks: zero sums, $\beta$ Hodge at every unit, the covering condition and the type conditions, $( \star  )$ on every sub-multiset, $N$, $c$, $| K |$, and the controls; see A.5).

\textbf{\ensuremath{\xi}\_\{35\}} (carrier level $m = 70$, a $5 | 3$ split). $a = ( 2 , 6 , 10 , 56 , 66 )$, $\kappa = ( 43 , 45 , 52 )$; $\beta = a | \kappa$ of length $8$. $g_{a} = 2$, $| K_{a} | = 2 \cdot 70^{3}$, $m' = 35$.
Pattern, $d = 7$, $k = 9$:
$3 \times ( 2 , 0 , 0 , 0 , 1 )$, $1 \times ( 0 , 0 , 0 , 5 , 0 )$, $2 \times ( 0 , 3 , 0 , 1 , 1 )$, $1 \times ( 0 , 0 , 7 , 0 , 0 )$; specials $1 \times ( 0 , 0 , 0 , 0 , 1 )$ (residue $66$) and $1 \times ( 1 , 1 , 0 , 0 , 1 )$ (residue $4$).
Both specials are totally ramified (index $35$). Chosen root $( 1 , 1 , 0 , 0 , 1 )$, multiplicity $1$, special, $c = 1$; it lies over the three coordinate planes $x_{0} = x_{1} = x_{4} = 0$: $S$ is a set of $70$ points. $N = 7 ! / ( 3 ! \cdot 2 ! ) = 420 = 2^{2} \cdot 3 \cdot 5 \cdot 7$. Multiplier $c N | K | = 2^{6} \cdot 3 \cdot 5^{4} \cdot 7^{4}$; primes $\{ 2 , 3 , 5 , 7 \}$.

\textbf{\ensuremath{\xi}\_\{44\}} (carrier level $m = 44$, $5 | 3$). $a = ( 1 , 5 , 8 , 33 , 41 )$, $\kappa = ( 9 , 37 , 42 )$; $g_{a} = 1$, $| K_{a} | = 44^{3}$.
Pattern, $d = 11$, $k = 13$:
$1 \times ( 0 , 0 , 11 , 0 , 0 )$, $1 \times ( 0 , 0 , 0 , 4 , 0 )$, $5 \times ( 1 , 1 , 0 , 0 , 2 )$, $3 \times ( 1 , 2 , 0 , 1 , 0 )$, $1 \times ( 3 , 0 , 0 , 0 , 1 )$; specials $2 \times ( 0 , 0 , 0 , 2 , 0 )$ (residue $22 = 44 / 2$, index $2$).
Chosen root $( 3 , 0 , 0 , 0 , 1 )$, a part of multiplicity $1$, $e = 2$, $c = 2$; $S$ is the Fermat curve $x_{0} = x_{4} = 0$. $N = 11 ! / ( 5 ! \cdot 3 ! \cdot 2 ! ) = 27720 = 2^{3} \cdot 3^{2} \cdot 5 \cdot 7 \cdot 11$. Multiplier $2^{10} \cdot 3^{2} \cdot 5 \cdot 7 \cdot 11^{4}$; primes $\{ 2 , 3 , 5 , 7 , 11 \}$.

\textbf{\ensuremath{\xi}\_\{51\}} (carrier level $m = 102$, $5 | 5$). $a = ( 1 , 7 , 51 , 60 , 85 )$, $b = 91 \cdot ( 1 ,\allowbreak  34 ,\allowbreak  44 ,\allowbreak  56 ,\allowbreak  69 ) = ( 91 ,\allowbreak  34 ,\allowbreak  26 ,\allowbreak  98 ,\allowbreak  57 )$; $\beta = a | b$ of length $10$; $g_{a} = g_{b} = 1$, $| K | = 102^{3}$ each. (The pattern of $b$ is written for the representative $b_{0} = ( 1 , 34 , 44 , 56 , 69 )$; the conditions are invariant under a unit multiple, and so is $Y_{b}$.)
Block $a$, $d = 18$, $k = 20$: $1 \times ( 0 , 0 , 0 , 0 , 6 )$, $1 \times ( 0 , 0 , 0 , 17 , 0 )$, $9 \times ( 0 , 0 , 2 , 0 , 0 )$, $1 \times ( 0 , 6 , 0 , 1 , 0 )$, $6 \times ( 3 , 2 , 0 , 0 , 1 )$; specials $2 \times ( 0 , 0 , 0 , 0 , 3 )$ (residue $51$, index $2$). Chosen root $( 0 , 6 , 0 , 1 , 0 )$ (part, multiplicity $1$, $c = 2$, $S$ a Fermat curve). $N_{a} = 12252240 = 2^{4} \cdot 3^{2} \cdot 5 \cdot 7 \cdot 11 \cdot 13 \cdot 17$.
Block $b_{0}$, $d = 18$, $k = 20$: $3 \times ( 0 , 0 , 0 , 3 , 2 )$, $1 \times ( 0 , 0 , 8 , 1 , 0 )$, $6 \times ( 0 , 3 , 0 , 0 , 0 )$, $8 \times ( 2 , 0 , 1 , 1 , 0 )$; specials $2 \times ( 1 , 0 , 1 , 0 , 6 )$ (residue $51$). Chosen root $( 0 , 0 , 8 , 1 , 0 )$ ($c = 2$, curve). $N_{b} = 18378360 = 2^{3} \cdot 3^{3} \cdot 5 \cdot 7 \cdot 11 \cdot 13 \cdot 17$.
Multiplier $\Pi c N | K |$: primes $\{ 2 , 3 , 5 , 7 , 11 , 13 , 17 \}$.

\textbf{\ensuremath{\xi}\_\{52\}} (carrier level $m = 52$, $5 | 5$). $a = ( 1 , 5 , 16 , 37 , 45 )$, $b = 29 \cdot ( 1 ,\allowbreak  6 ,\allowbreak  14 ,\allowbreak  34 ,\allowbreak  49 ) = ( 29 ,\allowbreak  18 ,\allowbreak  42 ,\allowbreak  50 ,\allowbreak  17 )$; $| K | = 52^{3}$ each.
Block $a$, $d = 16$, $k = 18$: $5 \times ( 0 , 0 , 0 , 3 , 1 )$, $1 \times ( 0 , 0 , 13 , 0 , 0 )$, $1 \times ( 0 , 1 , 1 , 0 , 3 )$, $1 \times ( 0 , 3 , 0 , 1 , 0 )$, $8 \times ( 2 , 1 , 0 , 0 , 1 )$; specials $2 \times ( 0 , 2 , 1 , 0 , 0 )$ (residue $26$). Chosen root $( 0 , 1 , 1 , 0 , 3 )$ (part, multiplicity $1$, $c = 2$, $S$ a finite set). $N_{a} = 2162160 = 2^{4} \cdot 3^{3} \cdot 5 \cdot 7 \cdot 11 \cdot 13$.
Block $b_{0} = ( 1 , 6 , 14 , 34 , 49 )$, $d = 7$, $k = 9$: $1 \times ( 0 , 0 , 5 , 1 , 0 )$, $3 \times ( 0 , 1 , 0 , 0 , 2 )$, $2 \times ( 2 , 0 , 0 , 3 , 0 )$, $1 \times ( 3 , 0 , 0 , 0 , 1 )$; specials $2 \times ( 0 , 2 , 1 , 0 , 0 )$ (residue $26$). Chosen root $( 0 , 0 , 5 , 1 , 0 )$ ($c = 2$, curve). $N_{b} = 210 = 2 \cdot 3 \cdot 5 \cdot 7$.
Multiplier primes $\{ 2 , 3 , 5 , 7 , 11 , 13 \}$.

\textbf{\ensuremath{\xi}\_\{57\}} (carrier level $m = 114$, $5 | 5$). $A = ( 39 , 57 , 63 , 80 , 103 )$, $B = ( 1 , 25 , 43 , 57 , 102 )$; $\beta = A | B$ of length $10$; $| K | = 114^{3}$ each.
Block $A$, $d = 4$, $k = 6$: $1 \times ( 0 , 2 , 0 , 0 , 0 )$, $1 \times ( 1 , 0 , 1 , 3 , 0 )$, $1 \times ( 1 , 0 , 3 , 0 , 0 )$, $1 \times ( 2 , 0 , 0 , 1 , 4 )$; specials $2 \times ( 0 , 1 , 0 , 0 , 0 )$ (residue $57$). Chosen root $( 1 , 0 , 1 , 3 , 0 )$ (part, multiplicity $1$, $c = 2$, $S$ a finite set). $N_{A} = 4 ! / 2 ! = 12 = 2^{2} \cdot 3$.
Block $B$, $d = 24$, $k = 26$: $1 \times ( 0 , 0 , 0 , 0 , 19 )$, $11 \times ( 0 , 0 , 0 , 2 , 0 )$, $2 \times ( 0 , 1 , 5 , 0 , 1 )$, $3 \times ( 1 , 5 , 0 , 0 , 1 )$, $7 \times ( 3 , 1 , 2 , 0 , 0 )$; specials $2 \times ( 0 , 0 , 0 , 1 , 0 )$ (residue $57$). Chosen root $( 0 , 0 , 0 , 0 , 19 )$ (part, multiplicity $1$, one positive entry: $S$ is the Fermat surface $x_{4} = 0$; $c = 2$). $N_{B} = 24 ! / ( 11 ! \cdot 2 ! \cdot 3 ! \cdot 7 ! \cdot 2 ! ) = 128501493120 = 2^{7} \cdot 3^{3} \cdot 5 \cdot 7 \cdot 11 \cdot 13 \cdot 17 \cdot 19 \cdot 23$.
Multiplier primes $\{ 2 , 3 , 5 , 7 , 11 , 13 , 17 , 19 , 23 \}$.

\textbf{The class test.} At each carrier level, $Q ( m_{q} ) = \{ q \}$ and $\sigma ( K ) / L_{2}^{+} \cong Z / 2$ (Proposition 5.1, Theorem 6.1); $\sigma ( \beta_{q} ) \notin L_{2}^{+}$ for the listed $\beta_{q}$ (exact lattice computations by at least two independent programs at every level). Every pattern above is covering and separated: $( \star  )$ was checked on all $185 ,\allowbreak  569 ,\allowbreak  1673 ,\allowbreak  1506 ,\allowbreak  1289 ,\allowbreak  138 ,\allowbreak  42 ,\allowbreak  6905$ sub-multisets of the eight patterns (in the order of the listing).

\textbf{Direct counts, small cases.} $\xi_{35}$: $420$ (Gr\"obner basis over $F_{p}$ at five primes by three programs, and over $Q$ at two points: degree $420$). Block $A$ of $\xi_{57}$: $12$. Second block of $\xi_{52}$ ($d = 7$): $210$ at two points over $F_{32003}$. For $\xi_{44}$ ($d = 11$) a numerical search found honest members through two random points (a partial search, not a count). These are checks of Proposition 7.7 on cases small enough to compute; the large counts ($d = 16 , 18 , 24$) rest on Proposition 7.7(b).

\textbf{A.3 Witnesses for the fourfold list.}

{\small\begin{longtable}{>{\raggedright\arraybackslash}p{0.071\linewidth}>{\raggedright\arraybackslash}p{0.083\linewidth}>{\raggedright\arraybackslash}p{0.759\linewidth}}
\toprule
level & coin & a Hodge tuple of the coin's class (length) \\
\midrule
\endhead
$33$ & $\xi_{33}$ & $( 1 , 4 , 16 , 22 , 25 , 31 )$ (6) \\
$39$ & $\xi_{39}$ & $( 1 , 7 , 16 , 22 , 34 , 37 )$ (6) --- falls at every $\ell \nmid 39$ (Prop. 7.4) \\
$70$ & $\xi_{35}$ & $( 6 , 20 , 33 , 43 , 52 , 56 )$ [Sal]; also $( 1 , 31 , 32 , 42 , 44 , 60 )$ (6) \\
$110$ & $\xi_{55}$ & $( 27 , 37 , 47 , 67 , 97 )$ [Sal], padded by $( 55 )$ (5 + 1) \\
$114$ & $\xi_{57}$ & $( 23 , 29 , 35 , 40 , 107 , 108 )$ [Sal] (6) \\
\bottomrule
\end{longtable}}

Among all $m \le 400$ and $m = 408 ,\allowbreak  416 ,\allowbreak  420 ,\allowbreak  440 ,\allowbreak  462 ,\allowbreak  510 ,\allowbreak  520 ,\allowbreak  528 ,\allowbreak  546 ,\allowbreak  612 ,\allowbreak  660 ,\allowbreak  770 ,\allowbreak  780 ,\allowbreak  840 ,\allowbreak  910$, the levels at which a class of length $\le 6$ appears that is not a lift from a smaller level are exactly $33 , 39 , 70 , 110 , 114$; at $105$ (where H. Li lists two seeds) $\dim V_{6} = \dim V_{4} = 2$, and the seeds are lifts of length-$4$ elements of level $21$ modulo $D + S$.

\textbf{A.4 The count at small degrees.} For $m \le 64$ the obstruction $\sigma ( K ) / L_{2}^{+}$ is $Z / 2$ exactly at $m = 33 , 35 , 39 , 44 , 51 , 52 , 55 , 57$ (first lengths $6 , 8 , 6 , 8 , 10 , 8 , 10 , 10$) and $0$ at the other $54$ degrees; at $m = 420$ it is $( Z / 2 )^{2}$ (one program). A second program confirms the formula of Theorem 6.1 at every $3 \le m \le 250$ and at $231 , 273 , 330$.

\textbf{A.5 Programs.} Every number above was computed in exact arithmetic, with controls that could fail: the extended lattice test and the table $3 \le d \le 180$ by two independent engines (and the count by a third at every $m \le 250$); the direct check of Aoki's Theorem C at $181 \le d \le 630$, the criterion at $33$ and $39$, and the join scalar each by two independent programs; the coin test $V_{4}$, $V_{6}$ by two programs at every $m \le 250$ and by one at the other levels of A.3; the five carriers of A.2 (patterns, $( \star  )$, $N$, $c$, $| K |$, the Hodge condition, the controls) by \texttt{verifica\_\allowbreak{}conteo.\allowbreak{}py}, independently of the programs that found them. The programs and their logs are deposited with this paper.

\section*{\texorpdfstring{References}{References}}
\addcontentsline{toc}{section}{\texorpdfstring{References}{References}}

\begingroup\small\setlist[itemize]{leftmargin=5.6em,labelwidth=5.2em,labelsep=0.4em,align=right}

\begin{itemize}
\item[{[AL]}] R. Amichis Luengo, \emph{The Heavy Sack Theorem}, v3, Zenodo, doi:10.5281/zenodo.23448368 (2026).
\item[{[AMV]}] E. Aljovin, H. Movasati, R. Villaflor Loyola, \emph{Integral Hodge conjecture for Fermat varieties}, J. Symbolic Comput. 95 (2019); arXiv:1711.02628.
\item[{[Aok83]}] N. Aoki, \emph{On some arithmetic problems related to the Hodge cycles on the Fermat varieties}, Math. Ann. 266 (1983) 23--54; Erratum, Math. Ann. 267 (1984) 572.
\item[{[Aok87]}] N. Aoki, \emph{Some new algebraic cycles on Fermat varieties}, J. Math. Soc. Japan 39 (1987) 385--396.
\item[{[BFLV]}] A. P. Braun, H. Fortin, D. L\'opez Garc\'ia, R. Villaflor Loyola, \emph{More on G-flux and general Hodge cycles on the Fermat sextic}, arXiv:2401.00470.
\item[{[Bha]}] D. Bhattacharjee, \emph{On the Hodge conjecture for Fermat varieties}, Zenodo, v1.9.0, doi:10.5281/zenodo.24055725 (2026).
\item[{[Bre]}] G. E. Bredon, \emph{Topology and Geometry}, Graduate Texts in Mathematics 139, Springer (1993).
\item[{[DS]}] A. Degtyarev, I. Shimada, \emph{On the topology of projective subspaces in complex Fermat varieties}, J. Math. Soc. Japan 68 (2016) 975--996; arXiv:1405.4683.
\item[{[FK]}] D. Favero, T. L. Kelly, arXiv:2609.12759 (2026), Theorem 1.8 and \S{}4.3.
\item[{[Ful]}] W. Fulton, \emph{Intersection Theory}, Ergebnisse der Mathematik und ihrer Grenzgebiete (3) 2, Springer (1984).
\item[{[dS]}] G. da Silva Jr., \emph{Notes on the Hodge conjecture for Fermat varieties}, Experimental Results 2 (2021); arXiv:2101.04739.
\item[{[Har]}] R. Hartshorne, \emph{Algebraic Geometry}, Graduate Texts in Mathematics 52, Springer (1977).
\item[{[Jum]}] R. Jumagulov, \emph{The Hodge conjecture for Fermat fourfolds of odd degree at most 199}, arXiv:2608.18134 (2026).
\item[{[Kub]}] D. S. Kubert, \emph{The universal ordinary distribution}, Bull. Soc. Math. France 107 (1979) 179--202; \emph{The Z/2Z cohomology of the universal ordinary distribution}, ibid. 203--224.
\item[{[Lam]}] K. Lamotke, \emph{The topology of complex projective varieties after S. Lefschetz}, Topology 20 (1981) 15--51.
\item[{[Li]}] H. Li, \emph{Residual characters of odd-degree Fermat fourfolds}, Zenodo (2026): version rStation v6 (9 November 2026), doi:10.5281/zenodo.24062410, the version read here (Theorem A, Lemma 2.3, Proposition 2.4); its version 4 (5 November 2026), doi:10.5281/zenodo.24054303, is the one cited by Hexagon's moderator for Lemma 2.3.
\item[{[MMRV]}] M. Miranda, H. Movasati, L. Rufino, R. Villaflor, \emph{Lengths of Hodge characters in Fermat varieties}, arXiv:2609.27301 (2026).
\item[{[Pet]}] T. Peterson, \emph{The Hodge conjecture for Fermat varieties of degree 35}, Zenodo, doi:10.5281/zenodo.22945544 (2026).
\item[{[Ph]}] F. Pham, \emph{Formules de Picard--Lefschetz g\'en\'eralis\'ees et ramification des int\'egrales}, Bull. Soc. Math. France 93 (1965) 333--367.
\item[{[Ran]}] Z. Ran, \emph{Cycles on Fermat hypersurfaces}, Compositio Math. 42 (1980), no. 1, 121--142.
\item[{[Sal]}] K. Saller, \emph{Least lengths of Aoki's exceptional Hodge classes on Fermat varieties, and degrees with four prime factors}, Zenodo, doi:10.5281/zenodo.23571028 (2026).
\item[{[Sch]}] S. Schreieder, \emph{Unramified cohomology, algebraic cycles and rationality}, arXiv:2106.01057.
\item[{[Shi79]}] T. Shioda, \emph{The Hodge conjecture for Fermat varieties}, Math. Ann. 245 (1979) 175--184.
\item[{[SK]}] T. Shioda, T. Katsura, \emph{On Fermat varieties}, T\^ohoku Math. J. 31 (1979) 97--115.
\item[{[Voi02]}] C. Voisin, \emph{Hodge Theory and Complex Algebraic Geometry I}, Cambridge Studies in Advanced Mathematics 76, Cambridge University Press (2002).
\item[{[Voi07]}] C. Voisin, \emph{Some aspects of the Hodge conjecture}, Japan. J. Math. 2 (2007) 261--296.
\item[{[Yam]}] K. Yamamoto, \emph{The gap group of multiplicative relationships of Gaussian sums}, Symposia Math. XV (1975) 427--440.
\end{itemize}

\endgroup

\end{document}